\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{xcolor,lmodern,amsmath,amssymb,amsthm,booktabs}
\usepackage[expansion=false]{microtype}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en},pdftitle={Rigidity and stability of Fourier eigenarrays},pdfauthor={Teo Banica and Santiago Pineda Montoya}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{question}[theorem]{Question}

\newtheorem{introtheorem}{Theorem}

\theoremstyle{remark}

\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}
\newcommand{\E}{E}
\newcommand{\Prob}{P}
\newcommand{\Rea}{Re}

\title{Rigidity and stability of Fourier eigenarrays}
\author{\normalsize\MakeUppercase{Teo Banica and Santiago Pineda Montoya}}
\date{}

\begin{document}
\maketitle
\begin{abstract}
We study unimodular eigenvectors of the product Fourier transform on two finite abelian groups of the same order. For arrays whose columns are characters times phases, small squared residual $\delta$ forces agreement of the labels with an affine anti-isometry outside a proportion $\delta/4+O(\delta^2)$. We obtain a sharp cubic estimate in terms of the distance to the nearest exact solution in this class and compute the minimum squared residual at order $7$. Renumbering the columns leads to the commutant of a single Fourier matrix. In odd prime order $p$ its unimodular elements near the Fourier matrix form a manifold of dimension $(p+1)/2$, with only a scalar circle of Hadamard matrices. At the cyclic Fourier matrix of order $9$ the largest smooth family through the matrix has dimension $3$, although smooth pieces of dimension $5$ accumulate there. From totally isotropic subgroups we construct tori of pairwise commuting complex Hadamard matrices and determine their joint spectral projections.
\end{abstract}
\begingroup
\color{linkred}\hypersetup{linkcolor=linkred}
\setlength{\parskip}{0pt}
\addtolength{\baselineskip}{1pt}
\renewcommand{\addvspace}[1]{}
\tableofcontents
\endgroup

\section*{Introduction}
\phantomsection\addcontentsline{toc}{section}{Introduction}

Take the Fourier matrix of order $5$, and multiply the labels of its columns by $2$, modulo $5$. The matrix obtained is
\[
 B=\begin{pmatrix}
 1&1&1&1&1\\
 1&w^2&w^4&w&w^3\\
 1&w^4&w^3&w^2&w\\
 1&w&w^2&w^3&w^4\\
 1&w^3&w&w^4&w^2
 \end{pmatrix},\qquad w=e^{2\pi i/5}.
\]
With the positive convention $F_5=(w^{xy})$, we have $F_5BF_5=5B$. Indeed the first summation in the product selects the unique index $t$ satisfying $x+2t=0$, and so $t=2x$. We can do the same at order $13$, by multiplying the labels by $5$. In both cases we have used a square root of $-1$.

At order $7$ there is no such square root. Could we use a more complicated permutation and multiply the columns by arbitrary phases? Can we at least come close to the desired equality? In the other direction, at an order where equality is possible, how much do we lose by interchanging 2 columns?

These questions arise in a model with 2 arrays of spins coupled by a Fourier matrix. If the second array can be chosen independently, any permutation of the columns works equally well. The stronger requirement that the 2 arrays coincide up to a global phase leads to the eigenvector problem considered here.

Let $G,H$ be finite abelian groups of the same order $n$, with perfect symmetric bicharacters $\gamma$ on $G$ and $\beta$ on $H$. Thus $x\mapsto\beta(x,\cdot)$ identifies $H$ with its dual, and similarly for $G$. Two groups of order $n$ can have quite different addition laws. We shall see that even a sufficiently good approximate solution in our class forces the two groups to be isomorphic. We index rows by $x\in H$ and columns by $y\in G$. We use the unitary
\[
 (UF)(x,y)=\frac1n\sum_{u\in H,\ t\in G}\beta(x,u)\gamma(y,t)F(u,t).
\]
The norm is given by $\|F\|_2^2=\E_{x,y}|F(x,y)|^2$, with uniform averages throughout. We call $B$ a graph array when
\[
 B(x,y)=\beta(x,\sigma(y))c(y),\qquad \sigma:G\to H,\quad c:G\to\T .
\]
Here $\T$ is the unit circle. We allow repeated labels, so that a graph array need not be a Hadamard matrix.

In the examples above, the permutation is an automorphism satisfying $b^2=-1$ in the prime field. In general we replace this scalar equation by
\[
 \varphi^t\varphi=-1,\qquad \varphi:G\to H,
\]
where the transpose is taken with respect to the two pairings. In full, an anti-isometry is a group isomorphism $\varphi$ satisfying $\beta(\varphi(y),\varphi(t))=\overline{\gamma(y,t)}$. Given such a $\varphi$, an element $a\in G$ with $2a=0$ and a scalar $z\in\T$, put
\[
 \sigma_0(y)=\varphi(y-a),\qquad c_0(y)=z\gamma(y,a),\qquad
 B_0(x,y)=\beta(x,\sigma_0(y))c_0(y).
\]
These are exactly the graph eigenarrays, with eigenvalue $\lambda_0=\gamma(a,a)=\pm1$. Our first result concerns approximate eigenarrays.

\begin{introtheorem}\label{intro:stability}
Let $B$ be a graph array on the paired groups $(H,\beta)$ and $(G,\gamma)$, and let $\lambda\in\T$. If $\delta=\|UB-\lambda B\|_2^2\le 1/100$, there is a graph eigenarray $B_0$ as above with
\[
 \Prob(\sigma\ne\sigma_0)\le\frac{\delta}{2+\sqrt{4-10\delta}},
 \qquad \|B-B_0\|_2^2\le\frac{\delta}{2-\sqrt\delta}.
\]
The map $\sigma_0$ is the unique affine map agreeing with $\sigma$ on more than $3/4$ of $G$. If $\lambda^4=1$, then $\lambda=\lambda_0$.
\end{introtheorem}

For the usual pairings at order $7$ this gives $\delta>1/100$. How much room is there in this bound? By a finite calculation in Theorem~\ref{seven} we obtain
\[
 \min_{\sigma,c,\lambda}\delta
 =2-\frac{2}{49}\left(11+8\cos\frac{3\pi}{7}+28\cos\frac{\pi}{7}\right)
 =0.4486818\ldots
\]
The minimum is attained by interchanging $1$ with $2$, $3$ with $4$ and $5$ with $6$, and reversing the phase at $0$, with $\lambda=-1$. Allowing repeated labels gives no improvement.

At orders admitting graph eigenarrays, the relevant quantity for a change of labels is the fraction of columns changed.

\begin{introtheorem}\label{intro:cost}
Fix the label map $\sigma_0$ of a graph eigenarray on $H\times G$. If $\sigma$ differs from $\sigma_0$ on a proportion $r$ of $G$, then
\[
 4r-10r^2\le \min_{c,\lambda}\|UB-\lambda B\|_2^2
 \le 4r-2r^2+2r/n\le 4r,
\]
where $B(x,y)=\beta(x,\sigma(y))c(y)$, $c:G\to\T$ and $\lambda\in\T$. As $n\to\infty$, the minima over nonaffine maps and over nonaffine permutations are respectively $4/n+O(n^{-2})$ and $8/n+O(n^{-2})$, uniformly over paired groups admitting graph eigenarrays.
\end{introtheorem}

What happens when the phases, too, are prescribed? Changing a label gives a column orthogonal to the one we started with. Changing a phase can give a column as close as we please to the initial one. The distance between arrays takes both effects into account.

\begin{introtheorem}\label{intro:cubic}
Suppose graph eigenarrays exist on $H\times G$. For a graph array $B$ let $d$ be its distance in $\|\cdot\|_2$ to the nearest graph eigenarray. Then
\[
 \left|\min_{\lambda\in\T}\|UB-\lambda B\|_2^2-2d^2\right|
 \le \frac{4}{3\sqrt3}\,d^3+2d^4,
\]
and the coefficient of $d^3$ is best possible as $d\to0$, uniformly in the groups.
\end{introtheorem}

We will also consider arrays with arbitrary entries on the unit circle. A fourth moment of the Fourier coefficients of the columns tells us how far an array is from the graph class. If we drop this extra condition, two different phenomena occur, even in a neighborhood of a Fourier matrix.

To explain this last part of the paper, assume that one anti-isometry exists. By renumbering the columns we can work with one group, one Fourier matrix $F$ and the equation $FC=\lambda CF$. In particular the fixed points are simply the matrices commuting with $F$. We can now ask whether every unimodular fixed point near $F$ is Hadamard. Here unimodular means that all entries have modulus one.

\begin{introtheorem}\label{intro:prime}
For an odd prime $p$, the unimodular matrices commuting with $F_p$ form, near $F_p$, a real analytic manifold of dimension $(p+1)/2$. The only Hadamard matrices on this manifold are the nearby scalar multiples $zF_p$, $|z|=1$.
\end{introtheorem}

At $p=3$ we obtain the complete picture. On fixing the top left entry to be $1$ we find a circle. The two Hadamard matrices on this circle are $F_3$ and its complex conjugate.

Does the dimension formula in Theorem~\ref{intro:prime} extend to odd composite orders? At $F_9$ the linearized equations have $6$ independent solutions. Five of them come from varying the rows and columns just as in prime order. Smooth pieces of dimension $5$ do occur arbitrarily close to $F_9$. The largest smooth family through $F_9$ itself has dimension only $3$, even if we drop orthogonality. The two obstructions responsible for this drop occur in degrees five and seven, as we will see in Theorem~\ref{nine}.

For a different picture take the group $\Z_m^2$ with $w=e^{2\pi i/m}$ and the Fourier matrix with entries $w^{ib+aj}$, the row and column being $(i,a)$ and $(j,b)$. The following result uses ordinary products of matrices at different parameters.

\begin{introtheorem}\label{intro:commuting}
For $f:\Z_m^2\to\T$ satisfying $f(i,j)=f(j,-i)$ put
\[
 (H_f)_{ia,jb}=w^{ib+aj}f(i,j),\qquad F=H_1.
\]
These are complex Hadamard matrices. For any two such functions $f,g$ we have
\[
 H_fH_g=H_{fg}F=H_gH_f.
\]
Moreover $H_f/m$ has finite order exactly when every entry of $H_f$ is a root of unity.
\end{introtheorem}

Up to permuting the columns, these matrices belong to the well-known deformations of Di\c t\u a \cite{dit}. The ordering of the columns matters for commutation. We obtain the same product formula starting from any totally isotropic subgroup of a paired finite abelian group, including groups where no corresponding direct product decomposition exists.

The exact problem has several antecedents. For the Maiorana-McFarland construction, see McFarland \cite{mcf}, Kumar, Scholtz and Welch \cite{ksw}, and the prime field discussion in \cite[Section~11]{ct}. In the binary case the affine and orthogonality conditions occur in the work of Carlet, Danielsen, Parker and Sol\'e \cite[Theorem~4.4]{cdps}. Kutsenko \cite[Theorem~1]{kut} treats even phase alphabets over binary vector spaces. For the Rayleigh quotient in this construction see Danielsen, Parker and Sol\'e \cite{rayleigh}. The criterion for permutations without phases over $\Z_q^m$ occurs in \cite{designs}. The exact argument is also related to the description of Fourier matrix equivalences by Tadej \cite[Lemma~4.22]{tad}. The quantitative problem here is to recover the exact structure from an error estimate, with no restriction on the phases.

The passage from commuting Hadamard matrices to self-dual bent vectors occurs in Armario, Egan, Kharaghani and \'O Cath\'ain \cite{general}. We study the fixed points of the same operator with just the modulus condition on the entries, then ask which ones have orthogonal rows. Our other starting points are the Fourier defect calculation \cite{defect,tzdef} and the study of continuous families in \cite{families}.

The paper is organized as follows. In Sections 1--2 we discuss the spin model and the exact solutions. In Sections 3--4 we recover the affine map and its pairing. Sections 5--6 give the estimates for the labels, phases and distance. Section 7 gives the arithmetic criteria and the minimum at order $7$. Section 8 deals with equivariance and matrix order. Section 9 gives a fourth moment test for arbitrary arrays. In Section 10 we pass to one Fourier matrix and study the local problem at odd primes and at order $9$. Sections 11 and 12 construct Hadamard tori and study their products and spectra.

\medskip
\noindent\textit{Acknowledgments.} OpenAI ChatGPT and Codex assisted with the mathematical exploration, the proofs, the computer programs and the preparation of this manuscript. Claude reviewed an earlier version and suggested the numerical questions at orders $7$ and $9$.

\section{Fourier matrices and spins}

The Fourier matrix of a finite abelian group has its rows indexed by group elements and its columns indexed by characters. To multiply this matrix by itself we need an identification of the 2 index sets. We will use a symmetric pairing, so that the resulting matrix is symmetric as well.

\begin{definition}
A symmetric bicharacter on a finite abelian group $H$ is a map $\beta:H\times H\to\T$ satisfying
\[
 \beta(x+u,v)=\beta(x,v)\beta(u,v),\qquad \beta(x,v)=\beta(v,x)
\]
for all $x,u,v\in H$. We call the pairing perfect when $\beta(x,\cdot)=1$ implies $x=0$.
\end{definition}

For a perfect pairing on a group of order $n$, the $n$ functions $\beta(\cdot,u)$ are distinct characters, hence form the full dual group. Write $F_H=(\beta(x,u))_{x,u\in H}$. The character sum
\[
 \sum_{u\in H}\beta(x,u)\beta(u,v)=n\,\mathbf1_{x+v=0}
\]
shows that $F_H^2/n$ is the permutation matrix of inversion. Also $F_HF_H^*=nI$, so $F_H$ is a complex Hadamard matrix, meaning a matrix with entries on the unit circle and pairwise orthogonal rows.

Take a second group $G$ of the same order with a perfect symmetric pairing $\gamma$. For arrays with rows indexed by $H$ and columns by $G$ we use
\[
 \langle B,D\rangle=\E_{x,y}B(x,y)\overline{D(x,y)},\qquad
 UB=\frac1n F_HBF_G.
\]
Here and below $\E$ is the uniform average over the indicated variables, taken independently. The operator $U$ is unitary, $U^2B(x,y)=B(-x,-y)$ and $U^4=1$.

In the spin model of \cite{ising,ct}, the coupling between 2 layers of spins is given by a Hadamard matrix. We take the complex spins to lie on $\T$ and the coupling to be the normalized Fourier matrix of $H\times G$. This gives the following energy per site.

\begin{definition}
For arrays $B,D:H\times G\to\T$ put
\[
 \mathcal E(B,D)=-\Rea\langle UB,D\rangle.
\]
We call $B$ bent when $|(UB)(x,y)|=1$ for every $x,y$.
\end{definition}

Viewed as vectors, the bent arrays are precisely the biunimodular vectors for the unitary $U$, in the terminology of F\"uhr and Rzeszotnik \cite{biunimodular}.

Minimizing over $D$ amounts to choosing separately the phase of each entry of $UB$. We obtain
\[
 \min_D\mathcal E(B,D)=-\E|UB|\ge -\|UB\|_2=-1,
\]
with equality precisely for bent arrays. For the same spins in both layers, up to a common phase $\lambda\in\T$, the energy satisfies
\[
 \mathcal E(B,\lambda B)+1=\tfrac12\|UB-\lambda B\|_2^2.
\]
Thus equality now requires an eigenarray. For the corresponding question about Hadamard bent sequences see Shi, Li, Cheng, Crnkovi\'c, Krotov and Sol\'e \cite{slc,complex}.

We first restrict each column to a scalar multiple of a character. This choice allows us to evaluate one of the Fourier sums exactly.

\begin{definition}
A graph array has the form
\[
 B(x,y)=\beta(x,\sigma(y))c(y)
\]
for a label map $\sigma:G\to H$ and phases $c:G\to\T$. Its squared residual at $\lambda\in\T$ is $\delta=\|UB-\lambda B\|_2^2$.
\end{definition}

The term graph refers to the support of the partial Fourier transform in the first variable. Both $c$ and $\sigma$ are uniquely determined, since $c(y)=B(0,y)$ and distinct characters are orthogonal.

\begin{proposition}\label{fibres}
For $S_x=\{t\in G:\sigma(t)=-x\}$, $k_x=\#S_x$ and $h=1-\#\sigma(G)/n$, we have
\[
 (UB)(x,y)=\sum_{t\in S_x}c(t)\gamma(y,t),\qquad
 \E_y|(UB)(x,y)|^2=k_x.
\]
The array is bent exactly when $\sigma$ is bijective. Its squared distance to the nearest bent graph array is $2h$, and $h\le\delta$ at every alignment.
\end{proposition}
\begin{proof}
Summing first over $u$ in
\[
 (UB)(x,y)=\frac1n\sum_{u,t}\beta(u,x+\sigma(t))\gamma(y,t)c(t)
\]
gives the first identity. Orthogonality on $G$ gives the second. Thus bentness requires $k_x=1$ for all $x$, which also suffices by the first formula.

Each empty fibre contributes a whole row of zeros to $UB$, giving $h\le\delta$. To get a bijection we must change at least $hn$ labels. We can do this by keeping one preimage of each attained value and reassigning the other labels to the missing values. Changed columns cost $2$ each in squared mean distance, whatever their phases. On the other columns we keep the old phases.
\end{proof}

A bijective label map also makes $B$ a complex Hadamard matrix. Thus all $n!$ choices of bijective labels minimize the energy with an independently chosen second layer. To distinguish them when the spins are aligned, we use the following identity.

\begin{proposition}\label{overlap}
Put $\mathcal K(y,t)=\gamma(y,t)\beta(\sigma(y),\sigma(t))$ and $\mathcal W(y,t)=\mathcal K(y,t)c(t)\overline{c(y)}$. Then
\[
 \langle UB,B\rangle=\E_{y,t}\mathcal W(y,t),\qquad
 \delta=\E_{y,t}|\mathcal W(y,t)-\lambda|^2
\]
for every graph array and every $\lambda\in\T$.
\end{proposition}
\begin{proof}
In the formula of Proposition~\ref{fibres}, each $t$ occurs precisely in the row $x=-\sigma(t)$. The conjugate character in that row contributes $\beta(\sigma(t),\sigma(y))$. Symmetry gives the first identity. Since $|\mathcal W|=1$ and $\|UB\|_2=\|B\|_2=1$, both squared errors equal $2-2\Rea(\bar\lambda\E \mathcal W)$.
\end{proof}

In particular, minimizing over $\lambda$ gives $2-2|\E \mathcal W|$. We will use both this formula and the one with $\lambda$ fixed.

For $G=H=\Z_2^m$ with the usual pairings, take a permutation $\sigma$ and $c(y)=(-1)^{g(y)}$. Then $B=(-1)^f$ with $f(x,y)=x\cdot\sigma(y)+g(y)$. The first double sum in the proof of Theorem~6 of Danielsen, Parker and Sol\'e \cite[Section~7.1]{rayleigh} gives precisely the overlap above in this case. With their normalization the Rayleigh quotient is $N_f=n^2\langle UB,B\rangle$.

\section{Exact graph eigenarrays}

To see how the 2 pairings enter, consider first an additive bijection $\sigma=\varphi$ with $c=1$. The overlap kernel is then itself a bicharacter. It is constant exactly when the pullback of one pairing is the conjugate of the other.

\begin{definition}
An anti-isometry is a group isomorphism $\varphi:G\to H$ satisfying
\[
 \beta(\varphi(y),\varphi(t))=\overline{\gamma(y,t)}
\]
for all $y,t\in G$. We write $G[2]=\{a\in G:2a=0\}$.
\end{definition}

For a morphism $\varphi:G\to H$ we define its transpose $\varphi^t:H\to G$ by
\[
 \gamma(\varphi^t(x),y)=\beta(x,\varphi(y)).
\]
Perfection of $\gamma$ gives existence and uniqueness, and the character law in $x$ gives additivity. Consequently $\varphi^t\varphi=-1$ is precisely the pairing condition. It implies injectivity, and hence bijectivity since the orders are equal.

There is an elementary way to see the minus sign. Start with an isomorphism $\varphi$ and the permuted Fourier matrix $B(x,y)=\beta(x,\varphi(y))$. At the row $x=\varphi(t)$ the sum in Proposition~\ref{fibres} selects the single label $-t$. Thus
\[
 (UB)(\varphi(t),y)=\overline{\gamma(y,t)},\qquad
 B(\varphi(t),y)=\beta(\varphi(t),\varphi(y)).
\]
At the origin the eigenvalue must be $1$. Equality everywhere is therefore equivalent to anti-isometry. The point of the next result is that additivity itself follows from the eigenvector equation when we start with arbitrary labels.

For the usual pairings on $G=H=\Z_q^m$, a permutation $\sigma$ and $c=1$, the condition
\[
 y\cdot t+\sigma(y)\cdot\sigma(t)=0\quad\text{in }\Z_q
\]
is the Maiorana--McFarland criterion of Shi, Lu, Armario, Egan, \"Ozbudak and Sol\'e \cite{designs}. We allow two different groups, arbitrary phases and an arbitrary map of sets.

A translation of the labels can be compensated by a character phase. The same translation occurs in both variables of the symmetric kernel, whereas the column phase occurs conjugated in one variable. This explains the condition on the translation in the following result.

\begin{theorem}\label{exact}
The graph eigenarrays of $U$ are precisely the arrays
\[
 B_0(x,y)=\beta(x,\varphi(y-a))z\gamma(y,a),
\]
where $\varphi:G\to H$ is an anti-isometry, $a\in G[2]$ and $z\in\T$. The eigenvalue is $\lambda_0=\gamma(a,a)=\pm1$.
\end{theorem}
\begin{proof}
An eigenarray is bent, so $\sigma$ is bijective. By Proposition~\ref{overlap} we have $\mathcal W(y,t)=\lambda$ everywhere. Dividing by the 2 axis values and multiplying by the value at the origin gives
\[
 1=\frac{\mathcal W(y,t)\mathcal W(0,0)}{\mathcal W(y,0)\mathcal W(0,t)}
   =\gamma(y,t)\beta(\varphi(y),\varphi(t)),\qquad \varphi(y)=\sigma(y)-\sigma(0).
\]
In particular $\beta(\varphi(y+u)-\varphi(y)-\varphi(u),\varphi(t))=1$ for all $t$. Surjectivity of $\varphi$ and perfection of $\beta$ give additivity, so $\varphi$ is an anti-isometry.

Write $\sigma(y)=\varphi(y-a)$. We have
\[
 \mathcal K(y,t)=\gamma(y,a)\gamma(t,a)\overline{\gamma(a,a)}.
\]
Comparing $\mathcal W(y,0)$ and $\mathcal W(0,y)$ with $\mathcal W(0,0)$ gives both $c(y)=c(0)\gamma(y,a)$ and $c(y)=c(0)\overline{\gamma(y,a)}$. Thus $2a=0$, and $\lambda=\overline{\gamma(a,a)}=\gamma(a,a)$. Conversely these choices give $\mathcal W=\lambda$ everywhere, as required.
\end{proof}

For the standard pairings on $G=H=\Z_p$ with $p$ an odd prime, every isomorphism is multiplication by a scalar $b$. There are no translations and the condition becomes $b^2=-1$. Thus there are 2 solutions up to a global phase if $p=1\ (4)$, and none if $p=3\ (4)$.

For $G=H=\Z_2$ with the standard pairing the translation gives the second sign. The 2 arrays up to phase are
\[
 \begin{pmatrix}1&1\\ 1&-1\end{pmatrix},
 \qquad
 \begin{pmatrix}1&-1\\ -1&-1\end{pmatrix},
\]
with eigenvalues $1,-1$, respectively. Both are normalized to have value $1$ at the origin.

\section{Approximate additivity}

The label map and the phases occur together in the overlap. We first want a conclusion about the labels alone. There is a simple test for affinity which ignores a translation of the values. Compare the increments of the map over two parallel edges of the same length. For an affine map they are identical. We shall estimate the probability of a disagreement using only the squared residual.

In the exact calculation we divided by the values on the axes. With a small average error we have no information on either axis. Instead, we compare parallel translates of the rows. For $f:G\to H$ write
\[
 \Delta_u f(y)=f(y+u)-f(y).
\]
We want to show that, for most $u$, the increment is nearly independent of $y$.

\begin{lemma}\label{derivative}
If the fraction $h$ of missing labels is less than $1/2$, then
\[
 \Prob_{u,y,y'}\big(\Delta_u\sigma(y)\ne\Delta_u\sigma(y')\big)
 \le\frac{2\delta}{1-2h}
\]
for independent uniform $u,y,y'\in G$.
\end{lemma}
\begin{proof}
Put $R_u(y,t)=\mathcal W(y+u,t)\overline{\mathcal W(y,t)}$. Since $y+u$ and $y$ are independent,
\[
 \E_{u,y,t}|R_u(y,t)-1|^2
 =2-2\E_t|\E_y \mathcal W(y,t)|^2
 \le 2-2|\E \mathcal W|^2\le 2\delta.
\]
The last step follows from $1-|\E \mathcal W|^2\le 2(1-|\E \mathcal W|)\le\delta$. Conditional on $u,t$, the mean squared distance between 2 independent copies of $R_u$ is twice its variance. Comparing with the constant $1$ therefore gives
\[
 \E_{u,y,y',t}|R_u(y,t)-R_u(y',t)|^2\le4\delta.
\]
On the other hand, for fixed $u,y,y'$ the quotient of these 2 unit numbers is, up to a phase independent of $t$,
\[
 \beta\big(\Delta_u\sigma(y)-\Delta_u\sigma(y'),\sigma(t)\big).
\]
Indeed the factor $\gamma(u,t)$ cancels. The distribution of $\sigma(t)$ has total variation distance $h$ from the uniform distribution on $H$. Its only deficits are at the missing labels and each such deficit is $1/n$. Thus the mean of a nontrivial character under this distribution has modulus at most $2h$.

When the increments differ, averaging the squared distance over $t$ gives at least $2-4h$. Comparison with $4\delta$ proves the assertion.
\end{proof}

We use the self-correction argument of Blum, Luby and Rubinfeld \cite{blr}. We recall the proof since the same elementary observation will give uniqueness.

\begin{lemma}\label{correction}
Suppose $f:G\to H$ satisfies
\[
 \Prob_{u,v}\big(f(u+v)\ne f(u)+f(v)\big)\le\varepsilon<1/6.
\]
There is a homomorphism $\varphi:G\to H$ with $\Prob(f\ne \varphi)\le\varepsilon/(1-2\varepsilon)$.
\end{lemma}
\begin{proof}
Fix $u$ and choose $y,v$ independently. Adding $v$ at $y+u$ and at $y$ gives the correct answer at both points except with probability at most $2\varepsilon$. Subtracting, we obtain
\[
 \Prob_{y,v}\big(\Delta_u f(y+v)=\Delta_u f(y)\big)\ge1-2\varepsilon.
\]
As $y+v$ and $y$ are independent, the left side is a sum of squares of probabilities. This sum is bounded by the largest probability. The most frequent value $\varphi(u)$ of the increment therefore occurs with probability at least $1-2\varepsilon$.

Now fix $u,v$. In the identity
\[
 \Delta_{u+v}f(y)=\Delta_u f(y+v)+\Delta_v f(y)
\]
the 3 increments simultaneously take their most frequent values with probability at least $1-6\varepsilon>0$. Hence $\varphi$ is additive. If $f(u)\ne \varphi(u)$, the test $f(u+y)=f(u)+f(y)$ fails for a proportion at least $1-2\varepsilon$ of all $y$. Averaging over $u$ gives the estimate.
\end{proof}

An affine map is a homomorphism plus a translation. We recover such a map by choosing the origin at a suitable point.

\begin{proposition}\label{affine}
If $\delta\le1/100$, there is an affine isomorphism $\sigma_0:G\to H$ with
\[
 r=\Prob(\sigma\ne\sigma_0)\le\frac{2\delta}{1-6\delta}\le\frac1{47}.
\]
This is the only affine map agreeing with $\sigma$ on more than $3/4$ of $G$.
\end{proposition}
\begin{proof}
For $b\in G$ put $f_b(v)=\sigma(b+v)-\sigma(b)$. The failure of additivity at $(u,v)$ is exactly the event
\[
 \Delta_u\sigma(b+v)\ne\Delta_u\sigma(b).
\]
Averaging over $b$ and using $h\le\delta$ in Lemma~\ref{derivative}, we find a $b$ for which the failure probability is at most $\varepsilon=2\delta/(1-2\delta)$. Apply Lemma~\ref{correction} and put $\sigma_0(y)=\varphi(y-b)+\sigma(b)$. The claimed bound follows by substitution.

The image of $\sigma_0$ contains at least $(1-h-r)n>n/2$ points. Since this image is a coset of a subgroup, it must be all of $H$. Finally 2 distinct affine maps agree on at most half the domain. Indeed their coincidence set is empty or a coset of the kernel of the difference of their linear parts, with this kernel proper in the latter case. This gives uniqueness.
\end{proof}

\section{Rigidity of the pairing}

Write $\sigma_0(y)=\varphi(y-a)$ for the affine isomorphism found above. A priori the group isomorphism $\varphi$ need not respect the pairings. We show that a wrong pairing causes a loss bounded away from zero, independently of the phases.

\begin{lemma}\label{characters}
Let $D:G\times G\to\T$ be a bicharacter and let $m$ be the number of distinct characters $D(y,\cdot)$. Then
\[
 \left|\E_{y,t}v(y)D(y,t)w(t)\right|\le\frac1{\sqrt m}
\]
for all $v,w:G\to\T$.
\end{lemma}
\begin{proof}
By Cauchy-Schwarz, the square of the left side is at most $\E_y|\E_t D(y,t)w(t)|^2$. The map $y\mapsto D(y,\cdot)$ is a homomorphism, so each of the $m$ characters occurs equally often. The sum of the squares over distinct characters is at most $\E|w|^2=1$ by Parseval.
\end{proof}

The remaining information is read from the Fourier coefficients
\[
 \widehat c(b)=\E_t c(t)\overline{\gamma(t,b)}.
\]
For a translation by $a$, the 2 coefficients at $a$ and $-a$ occur together.

\begin{theorem}\label{pairing}
Write the affine map of Proposition~\ref{affine} as $\sigma_0(y)=\varphi(y-a)$. If $\delta\le1/100$, then $\varphi$ is an anti-isometry and $2a=0$. Put $\lambda_0=\gamma(a,a)$. There exists $z\in\T$ such that
\[
 \E_y|c(y)-z\gamma(y,a)|^2\le\delta+8r,\qquad
 |\lambda-\lambda_0|^2\le\delta+8r
\]
with $r=\Prob(\sigma\ne\sigma_0)$.
\end{theorem}
\begin{proof}
Replace $\sigma$ by $\sigma_0$, keeping the phases and $\lambda$ fixed. In Proposition~\ref{overlap}, at most a fraction $2r$ of the pairs change. Each new squared error is at most $4$, so the new residual satisfies
\[
 \delta_0\le\delta+8r\le\frac1{100}+\frac8{47}<2-\sqrt2.
\]
Up to separate factors in the 2 variables the new kernel $\mathcal W_0$ is
\[
 D(y,t)=\gamma(y,t)\beta(\varphi(y),\varphi(t)).
\]
Since $|\E \mathcal W_0|\ge1-\delta_0/2>1/\sqrt2$, Lemma~\ref{characters} gives $m=1$. The character with $y=0$ is trivial, hence $D=1$ and $\varphi$ is an anti-isometry.

As in the proof of Theorem~\ref{exact}, we now have
\[
 \E \mathcal W_0=\overline{\gamma(a,a)}\,\widehat c(-a)\overline{\widehat c(a)}.
\]
If $-a\ne a$, the product has modulus at most $1/2$ by Parseval, which is impossible. Thus $2a=0$ and
\[
 1-\delta_0/2=\Rea(\bar\lambda\lambda_0)|\widehat c(a)|^2.
\]
Both factors are positive and at most $1$. Taking $z$ to be the phase of $\widehat c(a)$ gives the first estimate since the squared phase error is $2-2|\widehat c(a)|$. The second follows from $|\lambda-\lambda_0|^2=2-2\Rea(\bar\lambda\lambda_0)$.
\end{proof}

The preceding proof has recovered a graph eigenarray without optimizing our estimates. In particular $\delta+8r<2$ implies $\lambda=\lambda_0$ whenever $\lambda^4=1$. To obtain the precise cost of changing labels we have to separate the contributions of the changed and unchanged columns.

\section{The cost of moving columns}

Fix a graph eigenarray $B_0$ with labels $\sigma_0(y)=\varphi(y-a)$, phases $c_0(y)=z\gamma(y,a)$ and eigenvalue $\lambda_0$. Let $B$ be any graph array. We use the notation
\[
 S=\{y\in G:\sigma(y)=\sigma_0(y)\},\qquad g=\#S/n,\qquad r=1-g,\qquad w=c/c_0.
\]
A changed label costs a squared distance of $2$ in its column, since the two characters are orthogonal. Its effect on the eigenvector equation is different. In the overlap sum a changed label affects both a row and a column. There are two rectangles of relative area $rg$ where just one of the indices has changed, and a square of area $r^2$ where both have changed. The two rectangles account for the leading cost.

Only the phases on $S$ contribute to $\langle B,B_0\rangle$. Put
\[
 \rho=|\langle B,B_0\rangle|=|\E(\mathbf1_S w)|,\qquad s=\sqrt{g^2-\rho^2}.
\]
Thus $0\le\rho\le g$, and $s$ measures the variation of the phases on the unchanged columns.

\begin{lemma}\label{strips}
With the above notation we have
\[
 \left|\bar\lambda_0\langle UB,B\rangle-\rho^2\right|\le3r^2+2rs
\]
for arbitrary changes of labels and phases.
\end{lemma}
\begin{proof}
On $S\times S$ the quotient $\mathcal W/\lambda_0$ of Proposition~\ref{overlap} is $w(t)\overline{w(y)}$. The contribution of this square to the full average is exactly $\rho^2$. The square with both indices outside $S$ contributes at most $r^2$ in modulus. If $S$ is empty this suffices.

Fix $t$ outside $S$. For $y\in S$ the extra factor multiplying $w(t)\overline{w(y)}$ is
\[
 \chi_t(y)=\beta(\varphi(y-a),\sigma(t)-\sigma_0(t)).
\]
This is a nontrivial character times a constant. Its full average vanishes, and hence $|\E(\mathbf1_S\chi_t)|\le r$. Let $m=\E(w\mid S)$. By subtracting $m$ and applying Cauchy-Schwarz we obtain
\[
 \begin{aligned}
 |\E_y\mathbf1_S(y)\chi_t(y)\overline{w(y)}|
 &\le r|m|+\sqrt{g\,\E(\mathbf1_S|w-m|^2)}\\
 &\le r+\sqrt{g^2-g^2|m|^2}=r+s.
 \end{aligned}
\]
Averaging over $t$ outside $S$ gives at most $r(r+s)$. By symmetry of the pairings the transposed rectangle satisfies the same estimate, with the phases conjugated. Adding the 3 errors gives the result.
\end{proof}

This bound is useful when the phases are fixed. When we can choose them freely, a random choice on the changed columns eliminates both rectangles in expectation.

\begin{theorem}\label{cost}
For a prescribed map $\sigma$ differing from the label map of $B_0$ on a proportion $r$ of the columns, we have
\[
 4r-10r^2\le\min_{c,\lambda}\|UB-\lambda B\|_2^2
 \le 4r-2r^2+2r/n\le 4r.
\]
The upper bound holds even with $\lambda=\lambda_0$ fixed.
\end{theorem}
\begin{proof}
From Lemma~\ref{strips} we have
\[
 |\langle UB,B\rangle|\le g^2-s^2+3r^2+2rs
 \le g^2+4r^2=1-2r+5r^2.
\]
The formula for the optimal alignment gives the lower bound.

For the other direction, take $w=1$ on $S$ and let the $w(y)$ outside $S$ be independent uniform signs. In the average of $\mathcal W/\lambda_0$, the square $S\times S$ contributes $g^2$. All remaining terms have mean zero except those with $y=t$ outside $S$. These $rn$ terms have modulus $1$ before division by $n^2$. Thus some choice of signs gives
\[
 \Rea\big(\bar\lambda_0\langle UB,B\rangle\big)\ge g^2-r/n.
\]
Subtracting twice this bound from $2$ gives the desired estimate, since either $r=0$ or $r\ge 1/n$.
\end{proof}

For the minimum over nonaffine maps, the integrality of $rn$ is important. Among permutations there is the further restriction that one cannot move a single label.

\begin{corollary}\label{minimum}
Suppose the paired groups admit an anti-isometry. As $n\to\infty$, the minima of the squared residual over phases, alignments and labels are
\[
 \frac4n+O(n^{-2})\quad\text{and}\quad \frac8n+O(n^{-2})
\]
for nonaffine maps and nonaffine permutations, respectively, with absolute implied constants.
\end{corollary}
\begin{proof}
Change one label of $\sigma_0$, or transpose 2 labels in the permutation case. For $n>4$ the resulting map agrees with $\sigma_0$ on more than half of $G$, so it is nonaffine. Theorem~\ref{cost} gives the upper bounds $4/n$ and $8/n$.

A minimizer exists by compactness, and for $n\ge800$ its residual is at most $1/100$. By Proposition~\ref{affine} and Theorem~\ref{pairing} its map differs from an exact one on a fraction $r\le1/47$. We have $r\ge1/n$, or $r\ge2/n$ for permutations. Since $4r-10r^2$ is increasing on this interval, Theorem~\ref{cost} yields the lower bounds $4/n-10/n^2$ and $8/n-40/n^2$.
\end{proof}

Here is a direct check of the coefficient $8$ in the permutation case. Take $G=H=\Z_p$, $p=1\ (4)$, with the usual pairing and $\varphi(y)=by$, $b^2=-1$. Interchange the labels at $0,1$ and leave all phases equal to $1$. Writing $\tau$ for the transposition, the overlap is the mean of $w^{yt-\tau(y)\tau(t)}$, where $w=e^{2\pi i/p}$. The square off $\{0,1\}$ contributes $(p-2)^2$ to the sum. Each of the two mixed rectangles contributes $-2-w-\bar w$ by summing $w^y+w^{-y}$ away from $0,1$. The corner contributes $2+w+\bar w$. Thus
\[
 \|UB-B\|_2^2=2-2\frac{(p-2)^2-2-w-\bar w}{p^2}
 =\frac8p-\frac{4(1-\cos(2\pi/p))}{p^2}.
\]
This is the cost of the indicated interchange with the original phases. The lower bound above allows arbitrary choices of all the phases, even on the columns left in place.

This proves Theorem~\ref{intro:cost}. Among bent graph arrays with nonaffine labels, the best energy per site for aligned spins is therefore $-1+4/n+O(n^{-2})$. With an independent second layer, the minimum over the second layer is $-1$ for each bent array. Varying phases continuously at an exact label map gives arbitrarily small errors, so the restriction on the labels matters.

\section{A sharp cubic estimate}

Consider again a graph array $B$ and a fixed graph eigenarray $B_0$. We absorb a global phase into $B_0$ to minimize the distance. In terms of the numbers $\rho,g,r,s$ from the preceding section, this means
\[
 d^2=\min_{z\in\T}\|B-zB_0\|_2^2=2(1-\rho),\qquad
 s^2=(g-\rho)(g+\rho)\le d^2-2r.
\]
In particular $r\le d^2/2$. We can now optimize the mixed term in Lemma~\ref{strips}.

\begin{theorem}\label{cubic}
Let $d$ be the distance to the scalar multiples of any fixed graph eigenarray $B_0$. Then, writing $\delta_* =\min_{\lambda\in\T}\|UB-\lambda B\|_2^2$, we have
\[
 |\delta_*-2d^2|\le \frac4{3\sqrt3}d^3+2d^4
\]
for every graph array $B$. The same estimate holds for the distance to the set of all graph eigenarrays whenever this set is nonempty.
\end{theorem}
\begin{proof}
By Lemma~\ref{strips} the difference between $\delta_*$ and $2(1-\rho^2)$ is at most $6r^2+4rs$. Since $2(1-\rho^2)=2d^2-d^4/2$, we obtain
\[
 |\delta_*-2d^2|\le 2d^4+4r\sqrt{d^2-2r}.
\]
The maximum of $r\sqrt{d^2-2r}$ on $[0,d^2/2]$ is attained at $r=d^2/3$. This gives the first assertion. For the second, take a nearest eigenarray, which exists by compactness.
\end{proof}

We can make the leading error come entirely from the 2 mixed rectangles. The simplest example uses a real character, together with a quarter turn of the phase in one column.

\begin{proposition}\label{optimal}
For $G=H=\F_2^k$ with their standard pairings there exist graph arrays $B$ at distances $d\to0$ from the graph eigenarrays with
\[
 \delta_*=2d^2-\frac4{3\sqrt3}\,d^3+O(d^4)
\]
as $k\to\infty$. Reversing the quarter turn gives the same formula with a plus sign.
\end{proposition}
\begin{proof}
Put $n=2^k$, $r=1/n$, $u=\sqrt r$ and $B_0(x,y)=(-1)^{x\cdot y}$. Fix $b\ne0$ and put $\chi(y)=(-1)^{b\cdot y}$. Change just the label at $0$, from $0$ to $b$, and take
\[
 c(0)=i,\qquad c(y)=e^{iu\chi(y)}\quad(y\ne0).
\]
The unchanged columns give
\[
 \rho=|\cos u-r e^{iu}|=1-\tfrac32r+O(r^2).
\]
Every other exact label map agrees with the identity on at most half the domain and hence agrees with our map on a proportion at most $1/2+r$ of the domain. By Theorem~\ref{exact} the phase at fixed exact labels is unique up to a scalar. Thus for large $k$ the nearest graph eigenarray is a scalar multiple of $B_0$, and $d^2=3r+O(r^2)$.

For $y\ne0$ the sum of the 2 terms with indices $(0,y)$ and $(y,0)$ in the overlap is
\[
 \chi(y)\left(ie^{-iu\chi(y)}-ie^{iu\chi(y)}\right)=2\sin u.
\]
The remaining corner has weight $r^2$. It follows that
\[
 \langle UB,B\rangle=\rho^2+2r(1-r)\sin u+O(r^2)
 =\rho^2+2r^{3/2}+O(r^2).
\]
Taking the modulus and passing to $\delta_*$ gives the formula. Replacing $i$ by $-i$ reverses the mixed contribution and leaves $\rho$ unchanged.
\end{proof}

This completes the proof of Theorem~\ref{intro:cubic}. The same estimate now gives the distance asserted in Theorem~\ref{intro:stability}, together with explicit phase bounds.

\begin{theorem}\label{stability}
Suppose $\delta=\|UB-\lambda B\|_2^2\le1/100$. For the labels $\sigma_0$ of Proposition~\ref{affine} one can choose an exact graph eigenarray $B_0$ with phases $c_0$ and eigenvalue $\lambda_0$ such that
\[
 \begin{aligned}
 r&\le\frac{\delta}{2+\sqrt{4-10\delta}},&
 d^2=\|B-B_0\|_2^2&\le\frac{\delta}{2-\sqrt\delta},\\
 \E|c-c_0|^2&\le d^2+2r,&
 |\lambda-\lambda_0|^2&\le\frac{\delta}{1-\delta}.
 \end{aligned}
\]
In particular $\lambda=\lambda_0$ if $\lambda^4=1$.
\end{theorem}
\begin{proof}
Theorem~\ref{pairing} gives the exact label map. Since $r\le1/47$, solving $4r-10r^2\le\delta$ on the increasing branch gives the first bound.

Choose the global phase of $B_0$ to minimize $d$. On $S\times S$ the contribution to $\delta$ is
\[
 2g^2-2\Rea(\bar\lambda\lambda_0)\rho^2
 =2(g^2-\rho^2)+\rho^2|\lambda-\lambda_0|^2.
\]
Thus $\rho^2\ge(46/47)^2-1/200>(31/32)^2$, so $d<1/4$. Theorem~\ref{cubic} and $4/(3\sqrt3)<1$ give
\[
 \delta\ge\delta_*\ge(2-d-2d^2)d^2\ge\tfrac{13}{8}d^2.
\]
Hence $d\le(4/5)\sqrt\delta$. As $\sqrt\delta\le1/10$, this gives $d+2d^2\le\sqrt\delta$. Substitution proves the estimate for $d$.

On $S$ the squared column error is the squared phase error. Elsewhere the column error is $2$ and the phase error is at most $4$, giving the third inequality. Finally $\rho^2=(1-d^2/2)^2\ge1-d^2\ge1-\delta$. The estimate on $S\times S$ gives the last bound, and distinct fourth roots have squared distance at least $2$.
\end{proof}

The uniqueness statement is Proposition~\ref{affine}, so Theorem~\ref{intro:stability} follows. The leading coefficient $1/4$ in the label estimate is attained asymptotically by a single change of label, by Theorem~\ref{cost}.

\section{Arithmetic restrictions}

The existence question is a question about the 2 pairings alone. If $\varphi:G\to H$ is one anti-isometry, every other one is obtained uniquely by composing $\varphi$ on the right with an isometry of $(G,\gamma)$. Denote the latter group by $O(G,\gamma)$.

\begin{proposition}\label{count}
If the paired groups admit an anti-isometry, the number of graph eigenarrays up to multiplication by a scalar in $\T$ is
\[
 \#O(G,\gamma)\cdot\#G[2].
\]
The eigenvalues are all $1$ or are equally divided between $1$ and $-1$, according as $a\mapsto\gamma(a,a)$ is trivial or nontrivial on $G[2]$.
\end{proposition}
\begin{proof}
The labels in Theorem~\ref{exact} determine $\varphi$ by taking differences, and $a$ as the unique label preimage of $0$. This gives the count. The sign map is a character since the cross term $\gamma(a,b)^2$ is trivial on $G[2]\times G[2]$. A nontrivial sign character has a kernel of index $2$.
\end{proof}

Here is a local criterion for existence. For a finite abelian group $D$ with a perfect symmetric pairing $b$, write
\[
 b(x,y)=\exp(2\pi i\ell_b(x,y)),\qquad \ell_b:D\times D\to\Q/\Z.
\]
Write $D_p$ for the $p$-primary subgroup and $D_p[m]$ for its subgroup killed by $m$. Let $r_{p,k}$ be the number of cyclic summands of order exactly $p^k$ in $D_p$.

For every prime $p$ and $k\ge1$ consider the vector space
\[
 V_{p,k}=D_p[p^k]/\big(D_p[p^{k-1}]+pD_p[p^{k+1}]\big).
\]
Each cyclic factor of order $p^k$ contributes one dimension, and all other factors contribute zero. The pairing $p^{k-1}\ell_b$ induces a nonsingular symmetric form on this space, identifying $\tfrac1p\Z/\Z$ with $\F_p$. For odd $p$ write $d_{p,k}(b)$ for the square class of its determinant, with value $1$ in dimension zero. At $2$ we use instead
\[
 Z_k(b)=\sum_{x\in D_2}b(x,x)^{2^{k-1}}\qquad(k\ge1).
\]

\begin{theorem}\label{local}
Graph eigenarrays exist precisely when $G\simeq H$ and
\[
 \begin{aligned}
 d_{p,k}(\beta)&=(-1)^{r_{p,k}}d_{p,k}(\gamma)
 &&(p\text{ odd},\ k\ge1),\\
 Z_k(\beta)&=\overline{Z_k(\gamma)} &&(k\ge1).
 \end{aligned}
\]
If any of these conditions fails, every graph array has squared residual greater than $1/100$ for every $\lambda\in\T$.
\end{theorem}
\begin{proof}
By Theorem~\ref{exact} we must compare $\ell_\beta$ with $-\ell_\gamma$. The primary summands are orthogonal since the order of a cross pairing divides 2 coprime integers. We use the classification of linking pairings of Kawauchi and Kojima \cite[Theorem~4.1]{kk}. At odd primes, negating the form in dimension $r_{p,k}$ multiplies the determinant by $(-1)^{r_{p,k}}$.

At $2$ the phase invariant of Miranda \cite[Definition~2.2 and Corollary~4.5]{mir} is represented, for $Z_k\ne0$, by
\[
 Z_k(b)\big/\sqrt{\#D_2\cdot\#D_2[2^k]}.
\]
The zero value corresponds to the extra symbol $\infty$. To see this normalization, put $q(x)=b(x,x)^{2^{k-1}}$. Its polar pairing is $b(x,y)^{2^k}$, with radical $L=D_2[2^k]$. Thus $q$ is a character on $L$, and translation by $l\in L$ multiplies the sum by $q(l)$. If this character is nontrivial the sum vanishes. Otherwise $q$ descends to $D_2/L$ and the squared modulus of its sum on that quotient is $\#(D_2/L)$ by character orthogonality. Multiplication by $\#L$ gives the stated normalization for the sum on $D_2$.

To identify the exceptional case in this test, the character on $L$ is the diagonal sign of the form induced by $2^{k-1}\ell_b$ on $V_{2,k}$. Indeed it is trivial on $D_2[2^{k-1}]$ and on $2D_2[2^{k+1}]$, since replacing $x$ by $2x$ raises $b(x,x)$ to the fourth power. Its being trivial on all of $L$ says exactly that this induced form is alternating.

The ranks agree because the groups are isomorphic. Conjugation gives the sums of the negative pairing, proving the test. The gap follows from Theorem~\ref{stability}.
\end{proof}

Only finitely many conditions need checking. Above the largest exponent the ranks are zero and the sums at $2$ equal the group order of the $2$-primary part. For identical paired groups, the odd prime conditions say that each $r_{p,k}$ with $p=3\ (4)$ must be even. The remaining condition is that each $Z_k$ be real.

For instance the standard pairing on a cyclic group of odd order admits an anti-isometry to itself precisely when every prime divisor is $1$ modulo $4$. Thus $\Z_9$ fails, whereas $\F_3^2$ with its dot product passes. On $\Z_4$ with the standard pairing we have $Z_1=2+2i$, again an obstruction. For any paired group with the opposite pairing on the second side we can use the identity.

The following table counts graph eigenarrays of each sign up to phase. We use the standard product pairing on $H$ and either the standard pairing on $G$ or its conjugate.

\begin{center}
\begin{tabular}{ccrrrr}
\toprule
&&\multicolumn{2}{c}{Standard}&\multicolumn{2}{c}{Opposite}\\
\cmidrule(lr){3-4}\cmidrule(lr){5-6}
$H$&$G$&$+1$&$-1$&$+1$&$-1$\\
\midrule
$\Z_2$&$\Z_2$&1&1&1&1\\
$\Z_3$&$\Z_3$&0&0&2&0\\
$\Z_4$&$\Z_4$&0&0&4&0\\
$\Z_4$&$\Z_2^2$&0&0&0&0\\
$\Z_2^2$&$\Z_2^2$&4&4&4&4\\
\bottomrule
\end{tabular}
\end{center}

The script \texttt{bent3.py} checks the overlap and the table by arithmetic with roots of unity. Over the 10 choices it tests $70\,134$ normalized arrays with phases of order dividing the least common multiple of the group exponents. The 2 choices coincide in exponent $2$ and are counted separately. Theorem~\ref{exact} shows why normalizing $c(0)=1$ and using this phase alphabet finds every exact graph solution. The program also checks sparse changes of the labels in larger odd orders.

Let us return to order $7$. Even after we fix the labels, we have seven phases and the alignment to optimize. The symmetry of the kernel in Proposition~\ref{overlap} allows us to eliminate the seven phases in an upper bound. When the signs in this bound are incompatible on a triangle, we can subtract a definite amount. This gives the following computer-assisted result.

\begin{theorem}\label{seven}
With both pairings standard on $\Z_7$, the minimum squared residual over all graph arrays and all $\lambda\in\T$ is
\[
 2-\frac{2M}{49},\qquad M=11+8\cos(3\pi/7)+28\cos(\pi/7).
\]
Equality requires $\sigma=\pm\tau$ with $\tau=(1\ 2)(3\ 4)(5\ 6)$, where the minus sign negates the values, $\lambda=-1$ and $c(y)=-c(0)$ for $y\ne0$. These choices attain equality.
\end{theorem}
\begin{proof}
Put $w=e^{2\pi i/7}$, $k_{yt}=yt+\sigma(y)\sigma(t)$ and $P=\sum_{y,t}w^{k_{yt}}c(t)\overline{c(y)}$. We must maximize $\Rea(\bar\lambda P)$ by Proposition~\ref{overlap}. For the stated choices the pairs meeting $0$ contribute $-11$ to $P$. The other ordered pairs have exponents $2,3,4,5$ with multiplicities $4,14,14,4$. Thus $P=-M$.

Write $\lambda=e^{i\theta}$, $p_j=\cos(2\pi j/7-\theta)$, $s_j=\mathrm{sign}(p_j)$. Pairing the two orientations of each edge in $P$ gives the upper bound $\Rea(\bar\lambda P)\le\Rea(\bar\lambda Z)$, where
\[
 Z=\sum_y w^{k_{yy}}+2\sum_{y<t}s_{k_{yt}}w^{k_{yt}}.
\]
Indeed the difference is
\[
 \Rea(\bar\lambda(Z-P))=2\sum_{y<t}|p_{k_{yt}}|
 \left(1-s_{k_{yt}}\Rea(c(t)\overline{c(y)})\right).
\]
Call a triangle negative if the product of its three signs is $-1$. For each such triangle $T$ choose the exponent $j_T$ of an edge minimizing $|p_j|$ on $T$. The three parenthesized losses sum to at least $3/2$. Indeed absorb vertex signs into the three phases to make the three edge signs negative. The sum then equals $3/2$ plus half the squared modulus of the sum of the three changed phases. As each edge belongs to five triangles, we obtain
\[
 \Rea(\bar\lambda P)\le \Rea(\bar\lambda Z'),\qquad  Z'=Z-\frac35\sum_{T\text{ negative}}s_{j_T}w^{j_T}.
\]

The signs are constant in the $14$ open sectors of width $\pi/7$ centered at multiples of $\pi/7$. The ordering of the $|p_j|$ is constant on each half-sector, since ties between distinct exponents occur only at multiples of $\pi/14$. Both bounds extend to the endpoints by continuity. It remains to check a finite list of bounds, one for each map and sector.

The integer calculation in \texttt{seven.py} takes $\sigma(0)\le3$ by negation. Of the $14\cdot4\cdot7^6$ cases, $6\,585\,990$ have $|Z|<38$, and $2\,348$ further cases have $|Z'|<38$ on both halves. In the remaining six cases the coefficients of $Z$ are $(-11,0,4,14,14,4,0)$ and the only maps are $\tau$ and $-\tau$. Thus $Z=-M$ in these six cases.

Here are details on the strict comparisons. The numbers $2\cos(2\pi j/7)$ for $1\le j\le3$ are the roots in decreasing order of $X^3+X^2-2X-1$. By bracketing these roots and using the unit circle for the sines, the program constructs Gaussian integers $q_j$ with $|10^6w^j-q_j|<3$. Thus the error in using $\sum_j a_jq_j$ for $10^6\sum_j a_jw^j$ is at most $3\sum_j|a_j|$. This suffices for all comparisons, applied to $Z$, $5Z'$ and the inequality $38<M$.

Consequently equality forces $\lambda=-1$, and the losses on the edges at $0$ force $c(y)=-c(0)$ for $y\ne0$.
\end{proof}

\section{Equivariance and matrix order}

An invariant error set contains whole orbits. This gives another way to pass from approximate to exact agreement, even for actions that do not preserve the pairings.

Let $\Gamma$ act by automorphisms $\rho_g$ on $G$ and $\rho'_g$ on $H$. For $n>1$ let $n\nu$ be the smallest orbit size in $G-\{0\}$. Write $H^\Gamma$ for the fixed subgroup.

\begin{theorem}\label{equivariant}
Suppose $\sigma(0)=0$ and $\sigma\rho_g=\rho'_g\sigma$ for all $g\in \Gamma$. If
\[
 \delta\le1/100,\qquad \frac{\delta}{2+\sqrt{4-10\delta}}<\nu,
\]
then $\sigma_0$ of Proposition~\ref{affine} is equivariant and agrees with $\sigma$ off $0$. If $H^\Gamma=\{0\}$ or $\sigma$ is bijective, $\sigma$ is an additive anti-isometry and
\[
 \delta=2-2\Rea(\lambda)|\E c|^2,\qquad
 \min_{z\in\T}\E|c-z|^2=2(1-|\E c|)
\]
for the prescribed phases $c$ and alignment $\lambda$.
\end{theorem}
\begin{proof}
Each $(\rho'_g)^{-1}\sigma_0\rho_g$ has the same agreement with $\sigma$ as $\sigma_0$. Uniqueness forces equality. The disagreement set is now a union of orbits and, by Theorem~\ref{stability}, has size less than $n\nu$. This gives agreement off $0$.

The value $\sigma_0(0)$ is fixed and hence vanishes when $H^\Gamma=\{0\}$. Two permutations agreeing off one point must also agree at that point. In either case the translation vanishes. We have $\mathcal K=1$ in Proposition~\ref{overlap}, giving the formula for $\delta$. Minimizing the distance to a constant phase gives the other formula.
\end{proof}

Apply this observation to $G=H=\F_q$, $q=p^f$, with the pairing
\[
 \beta(x,y)=\gamma(x,y)=\exp\left(2\pi i\,Tr_{q/p}(xy)/p\right).
\]
Here $Tr_{q/p}$ is the field trace. The multiplicative group is transitive off the origin.

\begin{corollary}\label{powers}
For $\sigma(y)=b y^e$ with $b\ne0$ and $1\le e<q-1$, we have $\delta>1/100$ for every choice of phases and alignment unless
\[
 e=p^j\quad(0\le j<f),\qquad b^2=-1.
\]
For these exceptional labels the minimum is zero, attained precisely at constant phases and $\lambda=1$.
\end{corollary}
\begin{proof}
Let $t\in\F_q^\times$ act on the domain by $t$ and on the range by $t^e$. The latter action has no nonzero fixed point since $e<q-1$, and $\nu=(q-1)/q$. Thus a small residual forces additivity.

All intermediate binomial coefficients in $(y+z)^e$ vanish modulo $p$, since the separate degrees are below $q$. Writing $e=\sum_j e_jp^j$, we have
\[
 (1+T)^e=\prod_j(1+T^{p^j})^{e_j}.
\]
If $j$ is the first index with $e_j\ne0$, the coefficient of $T^{p^j}$ is $e_j$. Hence $e=p^j$. The anti-isometry condition becomes
\[
 Tr_{q/p}(b^2 u^{p^j})=-Tr_{q/p}(u)
\]
for every $u\in\F_q$. Invariance of the trace under Frobenius and perfection give $b^2=-1$. Conversely these conditions suffice, and the final assertion follows from Theorem~\ref{equivariant}.
\end{proof}

There are 2 different operations here. We can apply the product Fourier transform to an array, or we can regard that same square array, divided by $\sqrt q$, as a matrix and take its powers. The latter operation is appropriate for the transfer matrix in \cite{ct}.

For example, with $q$ odd and $q>4$ the ordinary Fourier matrix has square $q$ times inversion, so its normalized matrix has order $4$. Its identity label $b=e=1$ fails Corollary~\ref{powers} with every choice of phases.

In the other direction, every additive bijection $\varphi$ gives an unphased matrix $M=(\beta(x,\varphi(y))/\sqrt q)_{x,y}$ of finite order. Indeed with $\varphi^t$ the adjoint for the trace pairing, we have
\[
 (M^2)_{xz}=\frac1q\sum_y\beta(y,\varphi^t(x)+\varphi(z))=\mathbf1_{\varphi^t(x)+\varphi(z)=0}.
\]
This is a permutation matrix. In particular the labels passing Corollary~\ref{powers} always yield finite order when the phases are removed. Keeping the same phases changes the question.

\begin{proposition}\label{twentynine}
Let $w=e^{2\pi i/29}$ and $B(x,y)=w^{12xy}c(y)$, with $c(1)=w$ and $c(y)=1$ elsewhere. For the standard pairing on $\F_{29}$ we have
\[
 \|UB-B\|_2^2=\frac{112}{29^2}(1-\cos(2\pi/29))<\frac1{100},
\]
while $B/\sqrt{29}$ has infinite order.
\end{proposition}
\begin{proof}
Since $12^2=-1\ (29)$, the kernel $\mathcal K$ equals $1$. Thus the squared residual is $2-2|(28+w)/29|^2$, which gives the formula. For the inequality use $1-\cos t\le t^2/2$ and $\pi^2<10$.

Put $\pi_0=w-1$ and take a valuation $v$ on $\Q(w,\sqrt{29})$ above $29$ with $v(\pi_0)=1$. From $29=\prod_{j=1}^{28}(1-w^j)$ we get $v(29)=28$, since each factor divided by $\pi_0$ reduces to $-j$. In the trace
\[
 Tr(B)=\sum_{j=0}^{28}w^{12j^2}+w^{12}(w-1)
\]
the first sum is a quadratic Gauss sum. Its squared modulus is $29$, by the change of variables $(j,k)\mapsto(j-k,j+k)$ in the double sum. It is real since $12^2=-1\ (29)$, so its square is $29$ and its valuation is $14$. The extra term has valuation $1$. Thus $v(Tr(B/\sqrt{29}))=1-14=-13$. A finite order matrix has algebraic integer trace, being a sum of roots of unity. This is impossible here.
\end{proof}

The program \texttt{spins.py} checks the phase discrepancy counts and verifies the valuation of the trace independently by expanding to first order in $\pi_0$.

\section{General arrays}

A unimodular eigenarray can have columns quite different from characters. At order $3$, for the standard pairing, the graph construction gives no eigenarrays by Theorem~\ref{local}. Nevertheless, with $w=e^{2\pi i/3}$ the quadratic example of \c{C}e\c{s}melio\u{g}lu, Meidl and Pott \cite[Remark~6]{cmp} gives
\[
 F(x,y)=w^{2x^2+2xy+y^2},\qquad UF=-F.
\]
To check the sign, put $Q(v)=v^t Mv$ for $M=\left(\begin{smallmatrix}2&1\\1&1\end{smallmatrix}\right)$. Since $M^2=-I$ over $\F_3$, completing the square in $Q(v)+u^t v$ contributes the constant $-u^t M^{-1}u/4=Q(u)$. The remaining sum is
\[
 \sum_{x,y}w^{(x+y)^2+x^2}=(1+2w)^2=-3.
\]
The column at $y=0$ is nonconstant and has nonzero mean, excluding a character times a phase.

For comparison, \texttt{spins.py} enumerates the $3^9$ arrays of cube roots at order $3$ by the 2-dimensional Fourier transform. Of these, $486$ are bent, and these are exactly the exponentials of nonsingular quadratic forms with arbitrary linear and constant terms. The bent graph arrays and their transposes each account for $162$, and the 2 classes have $54$ arrays in common.

To approach the general case quantitatively, we first measure how well each column can be represented by one character.

\begin{definition}
For a unimodular array $F$ on the paired groups $(H,\beta)$ and $(G,\gamma)$, put
\[
 \widehat F_y(a)=\E_x F(x,y)\overline{\beta(x,a)},\qquad
 \eta=1-\E_y\sum_{a\in H}|\widehat F_y(a)|^4.
\]
We write $d_{\mathrm{gr}}(F)$ for the minimum of $\|F-B\|_2$ over all graph arrays.
\end{definition}

The fourth moment can be used without knowing the location of the largest coefficient. For the actual approximation we just take a largest coefficient in each column.

\begin{theorem}\label{round}
With $m_y=\max_a|\widehat F_y(a)|$, we have
\[
 \frac\eta2\le d_{\mathrm{gr}}(F)^2=2\E_y(1-m_y)\le2\eta.
\]
For $\lambda\in\T$ put $t=\|UF-\lambda F\|_2+2\sqrt{2\eta}$. If $t\le1/10$, there is a graph eigenarray $B_0$ satisfying
\[
 \|F-B_0\|_2\le\sqrt{2\eta}+\frac{t}{\sqrt{2-t}},\qquad
 |\lambda-\lambda_0|^2\le\frac{t^2}{1-t^2},
\]
where $\lambda_0$ is its eigenvalue.
\end{theorem}
\begin{proof}
The best phase for a given character is the phase of its Fourier coefficient when the latter is nonzero. Taking a largest coefficient gives the squared error $2(1-m_y)$. By Parseval,
\[
 m_y^4\le\sum_a|\widehat F_y(a)|^4\le m_y^2.
\]
Use $1-m_y^4\le4(1-m_y)$ and $1-m_y\le1-m_y^2$, and average over $y$. For the resulting graph array $B$ we have
\[
 \|UB-\lambda B\|_2\le\|UF-\lambda F\|_2+2\|F-B\|_2\le t
\]
by unitarity. Theorem~\ref{stability} and the triangle inequality give the conclusion.
\end{proof}

The upper constant $2$ cannot be decreased uniformly in the groups. Take $G=H=\F_p$ with $p$ an odd prime, the standard pairing and $F(x,y)=e^{2\pi i x^2/p}$. Each Fourier coefficient of a column has modulus $1/\sqrt p$. Indeed in the squared modulus of the unnormalized sum, grouping the 2 indices by their difference leaves a linear character sum which vanishes for each nonzero difference. Thus
\[
 \frac{d_{\mathrm{gr}}(F)^2}{\eta}=\frac{2(1-1/\sqrt p)}{1-1/p}\longrightarrow 2.
\]
The other constant will occur even among exact fixed points.

\section{One Fourier matrix}

Here is a change of variables which is useful as soon as the existence problem in Section 7 has a positive answer. In the first half of the paper we had to recover an isomorphism of groups from a map of sets. From now on we can choose such an isomorphism once and for all, and work with ordinary matrix multiplication.

\begin{proposition}\label{transport}
Choose an anti-isometry $\varphi:G\to H$, let $F=F_H$ and set
\[
 (TB)(x,v)=B(x,\varphi^{-1}(v)).
\]
Then $T$ takes graph arrays onto graph arrays, preserves their distances and satisfies
\[
 T(UB)=\frac1n F(TB)F^*.
\]
In particular $UB=\lambda B$ if and only if $FC=\lambda CF$ with $C=TB$.
\end{proposition}
\begin{proof}
This is a permutation of the columns. For a graph array the new labels and phases are $\sigma\varphi^{-1}$ and $c\varphi^{-1}$, with composition understood in both expressions. In the Fourier sum put $v=\varphi(y)$ and $w=\varphi(t)$. The right factor becomes
\[
 \gamma(y,t)=\overline{\beta(v,w)}=(F^*)_{wv}.
\]
This proves the formula. Multiplication on the right by $F$ gives the last assertion.
\end{proof}

For instance the solution in the introduction, with labels $y\mapsto 2y$ on $\Z_5$, becomes $F_5$ itself. The equation $F_5 B F_5=5B$ becomes $F_5 C=CF_5$. These are equations for the same entries arranged in different orders. It would be wrong to infer that $B$ and $C$ have the same eigenvalues. In particular we keep the original column order in Section 8.

The same argument gives the identity
\[
 \|UB-\lambda B\|_2^2=\frac1n\|FC-\lambda CF\|_2^2.
\]
In this formula both norms are normalized by averaging over the $n^2$ entries. Thus all the stability estimates have a formulation in terms of an ordinary commutator when $\lambda=1$.

We denote the common group by $G$ from now on, write $F=(\beta(x,y))_{x,y\in G}$ and use the operator
\[
 U(C)=FCF^*/n.
\]
In the earlier notation this amounts to taking the second pairing to be $\bar\beta$. In particular, if a residual at $\lambda=1$ is at most $1/100$ in squared norm for a graph array, the initial assumption needed for this change of variables follows from Theorem~\ref{pairing}. For an arbitrary array the corresponding implication needs an additional hypothesis, such as the fourth moment bound in Theorem~\ref{round}.

Listing the entries of $C$ row by row turns $U$ into $(F\otimes\bar F)/n$. For a Hadamard matrix $C$ commuting with $F$ this gives a self-dual bent vector, as in \cite{general}. In particular the tori of Sections 11 and 12 give continuous families of such vectors. Proposition~\ref{transport} applies to arbitrary arrays and arbitrary eigenvalues.

The fixed point $F$ is isolated up to scalars among the graph solutions, by Theorem~\ref{exact}. What happens if we vary the entries independently on the circle?

For $a,b\in G$ put $e_{ab}(x,y)=\beta(x,a)\beta(y,b)$. We write $F\circ h$ for the entrywise product of $F$ with a function $h$ on $G^2$. The basic calculation is
\[
 U(F\circ e_{ab})=\overline{\beta(a,b)}\, F\circ e_{-b,a}.
\]
Indeed the sum over the first input in the Fourier transform forces the second input to be $-x-a$. This calculation explains the occurrence of a rotation of order dividing $4$ in what follows.

We first give an upper bound by differentiating the fixed point equation at $F$. Write $\ell=\#G[2]$, $\ell_+=\#\{a\in G[2]:\beta(a,a)=1\}$ and
\[
 M=\#\{(a,b)\in G^2:\beta(a,b)^2=1\}
   =\sum_{a\in G}\frac{n}{\operatorname{ord}(2a)}.
\]
The last formula follows by counting the kernel of the character $\beta(2a,\cdot)$, with the order of $0$ taken to be $1$.

\begin{proposition}\label{tangent}
The real space of functions $h:G^2\to\R$ satisfying $U(F\circ h)=F\circ h$ has dimension
\[
 \frac{M+\ell^2-2\ell}{4}+\ell_+.
\]
This is an upper bound for the dimension of any smooth submanifold of unimodular fixed points through $F$.
\end{proposition}
\begin{proof}
A tangent vector to the entrywise torus at $F$ has the form $iF\circ h$ with $h$ real, so differentiation gives the asserted equation. Applying $U^2$ shows that $h(-x,-y)=h(x,y)$. Thus in the character expansion
\[
 h(x,y)=\sum_{a,b}u_{ab}\beta(x,a)\beta(y,b)
\]
the coefficients are real and satisfy $u_{-a,-b}=u_{ab}$.

The character calculation above gives
\[
 u_{-b,a}=\overline{\beta(a,b)}u_{ab}.
\]
Reality restricts the support to the $M$ pairs with $\beta(a,b)=\pm1$. On such a rotation orbit the sign is constant, and 2 rotations restore the coefficient. Thus every orbit of size $4$ or $2$ gives one real parameter, while a fixed pair $(a,a)$ gives one precisely when $\beta(a,a)=1$. These choices also suffice, by the character formula.

There are $\ell^2$ pairs fixed by the square of the rotation and $\ell$ fixed by the rotation itself. The dimension is therefore $(M-\ell^2)/4+(\ell^2-\ell)/2+\ell_+$, as claimed.
\end{proof}

We can do the same calculation with orthogonality imposed on the rows. For the general theory of the defect see Tadej and \.Zyczkowski \cite{tzdef} and \cite{defect}. For cyclic orders which are neither prime powers nor twice a prime, Hopkins and Nicoara \cite{hopkins} exhibit directions in the linearization which are not even limiting directions of Hadamard matrices at $F$. Here we impose commutation as well.

\begin{proposition}\label{both}
Put $M_0=\#\{(a,b)\in G^2:\beta(a,b)=1\}$ and $T_0=\#\{(a,b)\in G[2]^2:\beta(a,b)=1\}$. The real dimension of the common linearization at $F$ of unimodularity, commutation with $F$ and the Hadamard condition is
\[
 \frac{M_0+T_0+2\ell_+}{4}.
\]
If $n$ is odd, the Hadamard condition adds no restriction at first order.
\end{proposition}
\begin{proof}
For the perturbation with derivative $iF\circ h$, differentiating the scalar product of rows $x$ and $x+b$ gives, after division by $in$,
\[
 \E_y\overline{\beta(y,b)}\big(h(x,y)-h(x+b,y)\big)
 =\sum_a u_{ab}\beta(x,a)(1-\beta(b,a)).
\]
This vanishes for all $x,b$ exactly when the coefficients are supported on $\beta(a,b)=1$. On this set the rotation preserves the coefficients. Counting its orbits gives the formula, since the four fixed point counts are $M_0,\ell_+,T_0,\ell_+$. For odd $n$ the value $-1$ is impossible for a bicharacter.
\end{proof}

The last assertion suggests a question. Does orthogonality then follow locally from unimodularity and commutation? The answer is already negative for the smallest odd prime. In fact we can describe the local situation at every odd prime.

\begin{theorem}\label{primelocal}
For $G=\Z_p$ with $p$ an odd prime, in a neighborhood of $F$ the unimodular matrices commuting with $F$ form a real analytic manifold of dimension $(p+1)/2$. Every matrix on this manifold is symmetric. Its Hadamard matrices are just the nearby scalar multiples $zF$, $|z|=1$.
\end{theorem}
\begin{proof}
Write $J$ for inversion. Since $F^2=pJ$, any matrix $C$ commuting with $F$ satisfies $C(-x,-y)=C(x,y)$. Also $C^t$ commutes with $F$. We first compute the dimension of the space in which we shall solve the equations.

The projection onto the complex commutant of $F$ is the average of $1,U,U^2,U^3$. Their traces as maps on matrices are $p^2,1,1,1$. Indeed the trace of $U^j$ is $|Tr((F/\sqrt p)^j)|^2$. For the first power we use
\[
 |Tr(F)|^2=\sum_{x,y}\beta(x-y,x+y)=p,
\]
by the bijection $(x,y)\mapsto(x-y,x+y)$. For the square use $Tr(J)=1$ and for the cube use the adjoint. The commutant has complex dimension $d=(p^2+3)/4$.

The real and imaginary parts of $F$ are commuting real symmetric matrices, since $F$ is symmetric and normal. Diagonalize them by the same real orthogonal matrix. If the eigenvalue multiplicities of $F$ are $m_j$, then $\sum_jm_j^2=d$ and $\sum_jm_j=p$. In this basis the symmetric part $E$ of the commutant consists of symmetric blocks. Hence
\[
 \dim_{\R}E=2\sum_j\frac{m_j(m_j+1)}2=d+p.
\]

On $E$ consider the real analytic map $C\mapsto (|C(x,y)|^2-1)_{x,y}$. Its values are real arrays invariant under interchange and simultaneous negation of the indices. These two involutions commute. The dimension of the target space of invariant arrays is
\[
 \frac{p^2+p+1+p}{4}=\frac{(p+1)^2}{4},
\]
by counting the fixed points of the four permutations. We now check surjectivity of the differential at $F$.

By Proposition~\ref{tangent}, the kernel in the full commutant consists of the matrices $iF\circ h$ with $h$ real and with Fourier coefficients constant on the rotation orbits on the two axes and zero elsewhere. Indeed $\beta(a,b)=1$ means $a=0$ or $b=0$. Equivalently
\[
 h(x,y)=v(x)+v(y),\qquad v:\Z_p\to\R,\qquad v(-x)=v(x).
\]
The constant coefficient is split equally between the two summands. In particular the entire kernel is symmetric and has real dimension $(p+1)/2$. Subtracting this from $d+p$ gives exactly $(p+1)^2/4$. The implicit function theorem now gives the asserted manifold in $E$.

To check that there are no other solutions nearby, take the orthogonal projection onto this kernel in the full real vector space underlying the commutant, for the real part of the Hilbert--Schmidt scalar product. The map consisting of the squared moduli and this projection has injective differential at $F$, and is therefore locally injective. For a unimodular solution $C$ close to $F$, the matrices $C,C^t$ have the same image, since the kernel is symmetric. Thus $C=C^t$.

It remains to impose orthogonality. We recall the short proof of local isolation of the dephased prime Fourier matrix \cite{tzdef}. Multiply the rows and columns by phases so that the first row and column consist of ones. For the dephased equations we may work in real phase coordinates. The row calculation in Proposition~\ref{both}, without the commutation requirement, gives support on the two axes. Thus $h(x,y)=v(x)+w(y)$, which vanishes identically if it vanishes on the first row and column. The differential is injective, giving isolation by the inverse function theorem applied to a selection of independent equations.

Consequently any nearby Hadamard solution has the form $C(x,y)=\beta(x,y)d(x)d(y)$, by symmetry and a choice of square root for a global scalar. Simultaneous inversion with $y=0$ gives $d(-x)=d(x)$. The Fourier coefficients of $C/F$ taken entrywise are $\widehat d(a)\widehat d(b)$. The rotation equation at $(a,a)$ now gives
\[
 (1-\overline{\beta(a,a)})\widehat d(a)^2=0.
\]
For $a\ne0$ the first factor is nonzero. Thus $d$ is constant, proving the last assertion.
\end{proof}

For $p=3$ there is one free real parameter after removing the scalar. At first order we can take $v(0)=0$ and $v(1)=v(2)=1$. The phase derivative and the base matrix are
\[
 h=\begin{pmatrix}0&1&1\\1&2&2\\1&2&2\end{pmatrix},
 \qquad
 F=\begin{pmatrix}1&1&1\\1&w&w^2\\1&w^2&w\end{pmatrix},
 \qquad w=e^{2\pi i/3}.
\]
This derivative integrates inside the unimodular commutant. It also integrates among Hadamard matrices by multiplying rows and columns by phases. There is no curve with this derivative satisfying both requirements at once. In particular the dimension of the common linearization alone would give a misleading answer here.

The equations can be solved globally at order $3$. It is important here to allow all entries to vary. Multiplying by a global scalar is harmless since the commutator is linear, so we may normalize just the entry at $(0,0)$. Requiring the entire first row and column to consist of ones could discard solutions.

\begin{theorem}\label{threeglobal}
The unimodular matrices commuting with $F_3$, normalized by $C(0,0)=1$, form a smooth circle. They are precisely the matrices
\[
 C=\begin{pmatrix}1&b&b\\ b&c&d\\ b&d&c\end{pmatrix},
 \qquad 2b+c+d=1,\qquad b,c,d\in\T .
\]
They commute pairwise, and the only Hadamard matrices on this circle are $F_3$ and $\overline{F_3}$.
\end{theorem}
\begin{proof}
The commutant has dimension $3$, as seen in the proof of Theorem~\ref{primelocal}. Since the sum and the sum of squares of the multiplicities are both $3$, all multiplicities are $1$. Thus the commutant consists of polynomials in $F_3$. In particular it is abelian and all its matrices are symmetric. Commutation with inversion gives the indicated form. In the entry $(0,1)$ the two products $F_3C$ and $CF_3$ give respectively $b+c+d$ and $1-b$. Comparison of the remaining entries gives no additional condition.

For a fixed $b=e^{it}$ put $R=1-2b$. The equation $c+d=R$ asks for the two endpoints of a chord of the unit circle with midpoint $R/2$. We have $R\ne0$, and the necessary and sufficient condition is
\[
 |R|^2=5-4\cos t\le4,\qquad\text{or equivalently}\qquad \cos t\ge1/4.
\]
Thus $b$ runs through a closed arc. Above each interior point there are two ordered pairs, given by
\[
 c=\frac R2\pm i\frac{R}{|R|}\sqrt{1-\frac{|R|^2}{4}},
 \qquad d=R-c.
\]
They coincide at both endpoints. Gluing the two copies of the arc gives a circle. To check smoothness even at the endpoints, the differential of $(b,c,d)\mapsto 2b+c+d$ on $\T^3$ can lose rank only if $b,c,d$ lie on a common real line through $0$. The modulus of their weighted sum would then be an even integer, which excludes $1$.

Finally the scalar product of row $1$ with row $0$ is
\[
 b+(c+d)\bar b=b+\bar b-2=-4\sin^2(t/2).
\]
Thus orthogonality requires $b=1$. The remaining pair consists of $w,w^2$ in either order, giving the two asserted Hadamard matrices.
\end{proof}

This last formula measures the loss of orthogonality along the circle. The loss is quadratic in the local angle at each of the two Fourier matrices, explaining directly why the first derivative could not detect it. In contrast with the example at the beginning of Section 9, the Fourier factor on the right in the fixed point equation here is the adjoint of the one on the left.

At order $9$ the two axes still give a five-dimensional space of phase velocities $h(x,y)=v(x)+v(y)$ with $v$ even. A sixth direction is supplied by the frequencies $(\pm3,\pm3)$. It is tempting to try to integrate at least the first five directions, as in prime order. We will solve all but one of the equations for the moduli and examine the one left over.

\begin{theorem}\label{nine}
For the usual Fourier matrix $F_9$ the largest real dimension of a $C^2$ submanifold of unimodular matrices commuting with $F_9$ and containing $F_9$ is $3$. The answer remains $3$ for Hadamard matrices. There are smooth five-dimensional pieces of the unimodular solution set arbitrarily close to $F_9$. The phase velocity
\[
 h(x,y)=v(x)+v(y),\qquad v(x)=2\cos(2\pi x/9)+2\cos(4\pi x/9)
\]
cannot occur for a differentiable curve through $F_9$ of unimodular matrices commuting with $F_9$.
\end{theorem}
\begin{proof}
Theorem~\ref{torus} below, with $K=3\Z_9$, gives a Hadamard torus of dimension $3$. We prove the upper bound without imposing orthogonality.

\smallskip
\noindent\emph{Reduction to one equation.} Write $\omega=e^{2\pi i/9}$ and $C=F_9\circ E$. By Proposition~\ref{tangent}, the linearized phase space has dimension $6$. Indeed it has five parameters on the axes and one on the four pairs $(\pm3,\pm3)$. Every linearized phase is symmetric, so the local injectivity argument in the proof of Theorem~\ref{primelocal} gives $C=C^t$ near $F_9$. The character calculation now gives
\[
 \widehat E(-a,b)=\omega^{-ab}\widehat E(a,b),\qquad \widehat E(a,b)=\E_{x,y}E(x,y)\omega^{-ax-by}.
\]
Conversely, for symmetric arrays this identity implies commutation of $F_9\circ E$ with $F_9$. Since $E$ is invariant under simultaneous negation, its part $z$ even in the first variable is even in both and symmetric. Write $z=f+ig$ with $f,g$ real. Taking the sum and difference of the two Fourier coefficients gives
\[
 E=z+Tz,\qquad
 \widehat{Tz}(a,b)=\frac{\omega^{ab}-1}{\omega^{ab}+1}\widehat z(a,b).
\]
This multiplier is purely imaginary and odd in each index. Thus $Tf,Tg$ are purely imaginary, and comparison of the two parities in $|E|^2=1$ gives
\[
 f^2+g^2-(Tf)^2-(Tg)^2=1,\qquad fTg=gTf.
\]
Use pointwise products throughout. The first equation determines $f$ analytically near $(f,g)=(1,0)$ since its derivative in $f$ is twice the identity. Write $g=h+g'$ with $h$ supported in Fourier coordinates on $ab=0\ (9)$ and $g'$ on the complement. On this complement $T$ identifies the real symmetric arrays even in both variables with the purely imaginary symmetric arrays odd in both variables. Indeed the respective real dimensions are $15-6=9$ and $10-1=9$, and the multiplier never vanishes there. Thus the second equation on the complement determines $g'$ analytically in $h$, by the implicit function theorem. By uniqueness $f$ is even in $h$ and $g'$ is odd. At the origin the derivative of $E$ in the direction $h$ is $ih$, so these coordinates preserve the dimension of any tangent space under consideration.

Since $gTf-fTg$ is odd in both variables, its Fourier coefficients on the axes vanish. Of the remaining frequencies with $ab=0\ (9)$ only $(\pm3,\pm3)$ occur. The four coefficients are equal up to sign and purely imaginary. Thus the necessary and sufficient condition left is the single real equation
\[
 P(h)=0,\qquad P(h)=\widehat R(3,3)\in i\R,\qquad R=gTf-fTg.
\]

\smallskip
\noindent\emph{The first obstruction.} Let $T^\dagger$ be the reciprocal multiplier off $ab=0\ (9)$, zero elsewhere. With subscripts denoting homogeneous terms the equations give
\[
 f_2=-h^2/2,\qquad g_3=T^\dagger(hTf_2),\qquad
 f_4=-hg_3-\tfrac12\big(f_2^2-(Tf_2)^2\big).
\]
As $Th=0$ the linear term in $P$ vanishes. The cubic term vanishes too. Indeed consider three frequencies of $h$ adding to $(3,3)$. In the coefficient of $hT(h^2)$ sum over the three choices of the frequency outside $T$. Choosing a frequency with both coordinates divisible by $3$ gives zero. Otherwise exactly two frequencies have a unit coordinate, on the same axis, and their unit coordinates sum to a multiple of $3$. The two choices give opposite multipliers, since the omitted coordinate enters the exponent multiplied by $-3$. Hence the first possible obstruction is
\[
 P_5(h)=\widehat R_5(3,3),\qquad R_5=g_3Tf_2+hTf_4-f_2Tg_3.
\]
The remaining terms are $O(\|h\|^7)$. Thus $P_5$ must vanish on the tangent space to any smooth family through $F_9$ by taking a differentiable curve in each direction and dividing by the fifth power of the curve parameter.

Use six real coordinates on the kernel. Put $S=\widehat h(0,0)$ and write
\[
 \widehat h(\pm j,0)=\widehat h(0,\pm j)=a_j\quad(1\le j\le4),\qquad
 \widehat h(\pm3,\pm3)=X,
\]
where $(a_1,a_2,a_3,a_4)=(u+r,v+r,Y+X,r)$.
Here the signs in the mixed coefficient are independent. In these coordinates
\[
 \begin{aligned}
 P_5&=\alpha(u,v)Y^2+\Phi(u,v,r)X+\Psi(u,v,r),\\
 \alpha&=\tfrac{27}{2}(1+2\omega^3)(u^3-3uv^2+v^3)
 \end{aligned}
\]
with $\deg_r\Phi\le2$ and $\deg_r\Psi\le3$. Here $\Phi,\Psi$ denote homogeneous polynomials of degrees $4,5$. We detail the finite calculations used in the proof. They can all be carried out in $\Z[\omega]$ by clearing denominators, using $\omega^6+\omega^3+1=0$. Each product of arrays becomes the convolution of their Fourier coefficients in the two indices modulo $9$. The program \texttt{nine.py} computes $2f_2,18g_3,72f_4,72P_5$ in this order and checks the displayed form of $P_5$.

First, the constant and quadratic coefficients of $\Phi$ in $r$ vanish simultaneously only at $(u,v)=(0,0)$. Next, at each root $t$ of $1-3t^2+t^3$, the polynomials $\Phi(1,t,r),\Psi(1,t,r)$ have degrees two and three and are coprime. For these checks reduce modulo $19$ by sending $\omega$ to $4$, of order nine. At $u=1$ the first two coefficients in question are $15+12v^2+6v^4$ and $10+16v+12v^2$, with resultant $4$. Their leading coefficients are nonzero, which also takes care of $u=0$. For the second check the table gives coefficients in increasing powers of $r$.
\[
 \begin{array}{c|c|c|c}
 t&\Phi(1,t,r)&\Psi(1,t,r)&\operatorname{Res}_r\\ \hline
 11&(13,9,4)&(11,7,1,17)&13\\
 13&(15,14,4)&(0,13,7,9)&1\\
 17&(7,18,7)&(5,18,3,4)&4
 \end{array}
\]
Indeed these three residues exhaust the roots, so the product of the resultants over the roots, a symmetric expression, is nonzero before reduction. The same applies to the products of leading coefficients. For the specific velocity in the statement we have $(u,v,r,X,Y)=(1,1,0,0,0)$ and $P_5$ reduces to $3$, so this velocity is excluded.

\smallskip
\noindent\emph{The possible tangent spaces.} We claim that over $\C$ the only three-dimensional linear space in the five coordinates $(u,v,r,X,Y)$ on which $P_5$ vanishes is $u=v=0$. Consider its projection to $(u,v)$. On a nonzero direction with $\alpha=0$, scale to $(1,t)$. Every affine line in the corresponding fibre
\[
 \Phi(1,t,r)X+\Psi(1,t,r)=0
\]
is parallel to the $Y$-axis. In fact if $r$ varies, $\Phi$ would divide $\Psi$, and otherwise $X$ is fixed by coprimality.

This excludes a surjective projection, since the kernel would be the $Y$-axis, impossible at fibres with $\alpha\ne0$. It also excludes a rank one projection in a direction with $\alpha=0$, where an affine plane would be required. At rank one in a direction with $\alpha\ne0$, the required plane at a fixed nonzero $(u,v)$ must be a graph $Y=aX+br+c$ since it contains no line parallel to the $Y$-axis. Comparing the quadratic and linear terms in $X$ gives $a=0$ and $\Phi(u,v,r)=0$ for every $r$, contrary to the first check. This proves our claim.

The same conclusion holds over $\R$ by complexifying a linear space on which the polynomial vanishes. A tangent space of dimension at least $4$ projects, on dropping $S$, to a space of dimension at least $3$. Each three-dimensional subspace of its image must be the one just found. Thus the only candidate is the four-dimensional space $u=v=0$, with $S,r,X,Y$ free.

\smallskip
\noindent\emph{The obstruction of degree seven.} To exclude this last possibility we need one more homogeneous term. Write
\[
 \begin{split}
 g_5&=T^\dagger R_5,\\
 f_6&=-f_2f_4-hg_5-\tfrac12g_3^2+(Tf_2)(Tf_4)+\tfrac12(Tg_3)^2 .
 \end{split}
\]
The term $P_7$ is the Fourier coefficient at $(3,3)$ of
\[
 g_5Tf_2+g_3Tf_4+hTf_6-f_2Tg_5-f_4Tg_3 .
\]
On $u=v=X=S=0$, computing successively $648g_5,1296f_6,1296P_7$ by convolution gives
\[
 P_7=17496(1+2\omega^3)r^6(r-Y).
\]
Moreover $Q(u,v)=[r^3]\Psi(u,v,r)$ is a nonzero quadratic of rank one. Indeed the three coefficients of $Q/108$ in the basis $1,\omega,\ldots,\omega^5$ are
\[
 \begin{array}{c|rrrrrr}
 u^2&2&-2&-2&4&-1&-1\\
 uv&-2&2&2&-4&4&-2\\
 v^2&2&1&1&4&-1&2
 \end{array}
\]
and the discriminant vanishes using $\omega^6+\omega^3+1=0$.

If such a four-dimensional $C^2$ manifold existed, it would be a graph in the kernel coordinates over $(r,Y,X,S)$ by the inverse function theorem. Put $X=S=0$ and let $U_2,V_2$ be the quadratic terms of $u,v$ in $(r,Y)$. Since $u,v$ vanish to second order, $\alpha Y^2$ has order at least eight and only $r^3 Q$ in $\Psi$ can contribute at degree seven. Substituting $(tr,tY)$ for $(r,Y)$, dividing by $t^7$ and taking the limit at $0$ gives, after cancelling $r^3$ in the polynomial identity,
\[
 Q(U_2,V_2)=-17496(1+2\omega^3)r^3(r-Y).
\]
The left hand side is a constant times a square and the right hand side has the simple factor $r-Y$. This proves the upper bound.

\smallskip
\noindent\emph{Regular points nearby.} Set $h=tk$. The quotient $t^{-5}P(tk)$ extends analytically at $t=0$ to $P_5(k)$. At $(u,v,r,X,Y,S)=(1,0,0,0,0,0)$ we have $\Psi(1,0,0)=0$ and $\Phi(1,0,0)\ne0$, the latter reducing to $15$ modulo $19$. Thus $P_5$ vanishes with nonzero $X$ derivative there. The implicit function theorem supplies regular zeros for all sufficiently small $t\ne0$. At each of them we have a smooth hypersurface in the six real coordinates, proving the last assertion about dimension.
\end{proof}

\section{Hadamard tori}

The prime order calculation leads us to look for groups on which the deformation can be made without losing orthogonality. Consider a subgroup $K\subset G$ and its annihilator
\[
 L=K^\perp=\{x\in G:\beta(x,a)=1\text{ for all }a\in K\}.
\]
Put $W=\widehat K$ in additive notation, $m=\#K$ and $\pi(x)=\beta(x,\cdot)|_K$. Summing $\sum_{x\in G,a\in K}\beta(x,a)$ in both orders shows that $\#L=n/m$. Thus $\pi:G\to W$ is onto, and $L^\perp=K$.

Divide the Fourier matrix into blocks using the cosets of $L$ for both the rows and the columns. We would like to multiply each of these $m^2$ blocks by its own phase. The following criterion explains the role of isotropy in this problem.

\begin{proposition}\label{block}
For a function $f:W^2\to\T$ put
\[
 H_f(x,y)=\beta(x,y)f(\pi(x),\pi(y)).
\]
Every such $H_f$ is Hadamard if and only if $K\subset L$, or equivalently $\beta(a,b)=1$ for every $a,b\in K$.
\end{proposition}
\begin{proof}
The scalar product of rows $x,x'$ is
\[
 \sum_{t\in W} f(\pi(x),t)\overline{f(\pi(x'),t)}
       \sum_{\pi(y)=t}\beta(x-x',y).
\]
The inner sums vanish unless $x-x'\in K$. In this case isotropy gives $\pi(x)=\pi(x')$, and the phases disappear. This proves sufficiency by the original orthogonality of the Fourier matrix.

Conversely, choose $a\in K-L$ if one exists. Compare rows $a$ and $0$. Taking $f(\pi(a),t)=\overline{t(a)}$ and every other row of $f$ equal to $1$ makes the two rows of $H_f$ identical. Thus orthogonality for all choices forces isotropy.
\end{proof}

We assume henceforth that $K$ is totally isotropic and $m\ge2$. The group $G$ need not be a direct product with factor $K$. For instance we can use $G=\Z_{m^2}$ with its usual pairing and $K=m\Z_{m^2}$.

\begin{proposition}\label{ditatype}
Up to fixed row and column permutations the matrices $H_f$ belong to a Di\c t\u a deformation of two Fourier matrices, of orders $m$ and $n/m$.
\end{proposition}
\begin{proof}
Choose representatives $r_s$ of the cosets of $L$, indexed by $\pi(r_s)=s$, and representatives $t_j$ for $j\in G/K$. Write the row as $r_s+a$ with $a\in L$ and the column as $b+t_j$ with $b\in K$. The entry is
\[
 s(b)\,\beta(a,t_j)\,Q_{sj},\qquad
 Q_{sj}=\beta(r_s,t_j)f(s,\pi(t_j)).
\]
Indeed $\beta(a,b)=1$ and $\pi(b)=0$. The first factor is the character table of $K$, and the second is the character table of $L$, since $G/K$ is its dual under the pairing. This is the deformed tensor product of Di\c t\u a \cite{dit}, in the convention of \cite{formal}.
\end{proof}

The phase table varying in this product usually has restrictions. For instance, if $K=L$ the two tables have the same size, whereas for $K\subsetneq L$ several columns have the same variable part. The fixed factors $\beta(r_s,t_j)$ allow for the possibility that the group extension does not split.

\begin{theorem}\label{torus}
The matrix $H_f$ commutes with $F$ if and only if
\[
 f(s,t)=f(t,-s)\qquad(s,t\in W).
\]
These matrices form a torus of real dimension $(m^2+l^2+2l)/4$, where $l=\#W[2]$. It contains Hadamard matrices outside the graph class arbitrarily close to $F$.
\end{theorem}
\begin{proof}
The characters on $W^2$ pull back to $e_{ab}$ with $a,b\in K$. In the rotation calculation of Section 10 the extra factor $\overline{\beta(a,b)}$ is now $1$. Expanding $f$ in these characters gives
\[
 U(H_f)(x,y)=\beta(x,y)f(\pi(y),-\pi(x)).
\]
Surjectivity of $\pi$ gives the criterion. Each orbit of the rotation gives an independent phase. The four fixed point counts are $m^2,l,l^2,l$, giving the dimension by averaging.

Take $f(0,0)=z$ and all other values equal to $1$, with $z\in\T$ close to $1$ and $z\ne1$. The column at $y=0$ is nonconstant with mean $1+(z-1)/m\ne0$. Thus $H_f$ is outside the graph class, while $\|H_f-F\|_2=|z-1|/m$.
\end{proof}

The preceding example also shows exactly how much the graph approximation loses near such a fixed point.

\begin{corollary}\label{sharpeta}
Along the family with $f(0,0)=z$ and $f=1$ elsewhere, we have
\[
 \lim_{z\to1}\frac{d_{\mathrm{gr}}(H_f)^2}{\eta}=\frac12.
\]
Thus both constants in the first estimate of Theorem~\ref{round} are sharp.
\end{corollary}
\begin{proof}
Only a proportion $1/m$ of the columns change. After division by the original character each changed column is $1+(z-1)\mathbf1_{\ker\pi}$. Its Fourier coefficients have moduli
\[
 M=|1+(z-1)/m|,\qquad |z-1|/m\ \text{with multiplicity }m-1,
\]
and all others vanish, by character orthogonality. For $z$ close to $1$, $M$ is the largest modulus. Consequently
\[
 d_{\mathrm{gr}}(H_f)^2=\frac{2(1-M)}m,\qquad
 \eta=\frac{1-M^4-(m-1)|z-1|^4/m^4}m.
\]
Since $1-M^2=(m-1)|z-1|^2/m^2$, the quotient tends to $1/2$.
\end{proof}

The dimension in Theorem~\ref{torus} includes ordinary changes of phase. These can be separated without leaving our commuting family. This last point is special, since the usual equivalences of Hadamard matrices need not preserve commutation.

\begin{proposition}\label{dephase}
Dephasing at row and column $0$ sends the torus of Theorem~\ref{torus} onto a torus of commuting solutions of real dimension
\[
 \frac{m^2-2m+l^2}{4}.
\]
This is also the number of continuous parameters up to Hadamard equivalence.
\end{proposition}
\begin{proof}
Dephasing sends $f$ to
\[
 f_0(s,t)=\frac{f(s,t)f(0,0)}{f(s,0)f(0,t)}.
\]
On the axes we have $f(s,0)=f(0,s)=f(-s,0)$. Thus $f_0$ is still rotation invariant. It is arbitrary subject to this invariance and to having value $1$ on the axes. On the complement of the axes the four fixed point counts are
\[
 (m-1)^2,\quad l-1,\quad(l-1)^2,\quad l-1.
\]
This proves the formula. The dephased $H_f$ determines $f_0$ by division by $F$. For each of the finitely many pairs of row and column permutations another dephasing gives at most one equivalent dephased matrix. Hence these further identifications have finite fibres.
\end{proof}

Take $G=\Z_m^2$ with the hyperbolic pairing, namely
\[
 \beta((i,a),(j,b))=w^{ib+aj},\qquad
 w=e^{2\pi i/m},\qquad K=\{0\}\times\Z_m.
\]
In this ordering $\pi(i,a)=i$ and $H_f$ has entries $w^{ib+aj}f(i,j)$. To identify the Di\c t\u a family we interchange the two column coordinates. To test commutation we keep their original order. Here are the first few dimensions, including the dimension of the full dephased Di\c t\u a torus for comparison.
\begin{center}
\begin{tabular}{rrrrr}
\toprule
$m$ & Order & Commuting & Dephased commuting & Full dephased product\\
\midrule
2&4&3&1&1\\
3&9&3&1&4\\
4&16&6&3&9\\
5&25&7&4&16\\
6&36&11&7&25\\
\bottomrule
\end{tabular}
\end{center}

At order $9$ the phase table and its dephasing are
\[
 \begin{pmatrix}a&b&b\\ b&c&c\\ b&c&c\end{pmatrix}
 \ \longmapsto\
 \begin{pmatrix}1&1&1\\1&q&q\\1&q&q\end{pmatrix},
 \qquad q=ac/b^2.
\]
This is the diagonal circle in the four-parameter family of Tadej and \.Zyczkowski \cite[formula (130)]{tz}. It gives a continuum of inequivalent matrices. Indeed the rectangle on rows and columns $(0,0),(1,0)$ gives $q$ as the product of the diagonal entries divided by the product of the off-diagonal entries. The set of such quotients is finite for any fixed matrix and is unchanged by equivalence. In particular $q^3\ne1$ excludes equivalence to the starting Fourier matrix.

There are two natural dimension problems here. For the hyperbolic pairing over $\F_p$, $p$ odd, Proposition~\ref{tangent} gives $M=p^2+p(p^2-1)$ and $\ell=\ell_+=1$. The torus just constructed has dimension $(p^2+3)/4$, whereas the linearization gives $(p^3+p^2-p+3)/4$. At $p=3$ these numbers are $3$ and $9$. By Proposition~\ref{both} the same upper bound applies after imposing orthogonality.

\begin{question}\label{size}
For a finite abelian group with a perfect symmetric pairing, what is the largest dimension of a smooth family of unimodular matrices through $F$ commuting with $F$? What is the corresponding dimension for Hadamard matrices?
\end{question}

Theorem~\ref{primelocal} separates these questions at odd prime order. At the cyclic matrix $F_9$ the subgroup $K=3\Z_9$ gives a Hadamard torus of dimension $3$. This attains the upper bound of Theorem~\ref{nine} in both problems. The linearization has dimension $6$, the nearby regular pieces above have dimension $5$, and the largest smooth family through $F_9$ has dimension $3$.

For the hyperbolic example the two coordinate axes each give a choice of $K$. Mixing their characters brings back the extra factor $\overline{\beta(a,b)}$ in the rotation equation. We now examine what happens if we stay with a single $K$.

\section{Commuting families}

At order $3$ the simplicity of the Fourier spectrum implies that any two matrices commuting with $F_3$ commute with one another. In order $n>4$ this argument cannot work. There are only four possible eigenvalues of $F/\sqrt n$, so its commutant contains a full matrix algebra of size at least $2$. The fixed points constructed above have an additional property which concerns the ordinary product of matrices at different parameters.

\begin{theorem}\label{product}
Fix a totally isotropic subgroup $K$ and suppose that $f,g:W^2\to\T$ are invariant under $(s,t)\mapsto(t,-s)$. Then
\[
 H_f H_g=H_{fg}F=H_g H_f,
\]
where $fg$ is the pointwise product of the two functions.
\end{theorem}
\begin{proof}
Put $s=\pi(x)$ and $u=\pi(y)$. The entry of the product is
\[
 (H_fH_g)(x,y)=\sum_{t\in W} f(s,t)g(t,u)
      \sum_{\pi(z)=t}\beta(x+y,z).
\]
The inner sums vanish unless $x+y\in K$. If they can contribute we have $u=-s$ by isotropy, and thus $g(t,u)=g(s,t)$. We obtain precisely the sum for $H_{fg}F$, including the case where the sums vanish. Interchanging $f$ and $g$ proves commutation.
\end{proof}

The equality with $H_{fg}F$ holds with no condition on $f$ as soon as $g$ is invariant. It has a useful interpretation. Although multiplying two Hadamard matrices does not in general produce a Hadamard matrix even after normalization, we can remove the base matrix on one side and obtain a group.

\begin{corollary}\label{faithful}
Put $U_f=H_f/\sqrt n$, $U_1=F/\sqrt n$ and $V_f=U_fU_1^*$. On the torus of Theorem~\ref{torus} the map $f\mapsto V_f$ is a faithful unitary representation. Moreover
\[
 U_f\text{ has finite order}\quad\Longleftrightarrow\quad
 H_f\in B(n,r)\text{ for some }r,
\]
where $B(n,r)$ denotes the Hadamard matrices of order $n$ with entries among the $r$-th roots of unity.
\end{corollary}
\begin{proof}
We have $U_f U_g=U_{fg}U_1$, and $U_1$ commutes with every $U_f$. Thus $V_fV_g=V_{fg}$, with $V_1=I$. Since $\pi$ is onto, $H_f$ determines $f$. This gives faithfulness. The order of $U_1$ divides $4$, so $U_f$ has finite order precisely when $V_f$ does. This means that every value of $f$ is a root of unity. The entries of $F$ are themselves roots of unity, giving the result.
\end{proof}

This criterion concerns the indicated representatives. In Proposition~\ref{twentynine} even a very small change of a column phase gave an infinite order unitary with all the unnormalized entries roots of unity. The extra product identity here rules out that phenomenon. In fact for a fixed representative we can bound the order in both directions. If $f$ has order $h$ for pointwise multiplication and $U_f$ has order $k$, the identities $U_f=V_fU_1$ and $V_f=U_fU_1^*$ give
\[
 k\mid\operatorname{lcm}(4,h),\qquad h\mid\operatorname{lcm}(4,k).
\]
In particular the odd parts of $h$ and $k$ coincide.

There is a direct simultaneous spectral decomposition. It also explains why the parameter torus has such a simple action when $G$ is a nontrivial extension. For $s\in W$ let $P_s$ be the diagonal projection onto the coordinates with $\pi(x)=s$, and put $Q_t=U_1P_tU_1^*$.

\begin{proposition}\label{projections}
The $m^2$ products $E_{st}=P_sQ_t$ are pairwise orthogonal projections of rank $n/m^2$ with sum $I$. For every phase table $f$ one has
\[
 V_f=\sum_{s,t}f(s,t)E_{st},\qquad
 U_1 E_{st} U_1^*=E_{-t,s}.
\]
In particular, on rotation-invariant parameters each orbit of length $j$ contributes the character $f\mapsto f(s,t)$ of multiplicity $jn/m^2$ to the representation.
\end{proposition}
\begin{proof}
The formula
\[
 (Q_t)_{xy}=\frac1n\sum_{\pi(z)=t}\beta(x-y,z)
\]
shows that $Q_t$ is supported on $x-y\in K$. There $\pi(x)=\pi(y)$, so $Q_t$ commutes with every $P_s$. This proves the projection assertions except for the rank. Every diagonal entry of $Q_t$ is $1/m$, and $P_s$ has rank $n/m$. Taking traces gives the rank.

Multiplying $U_f=\sum_{s,t}f(s,t)P_s U_1P_t$ by $U_1^*$ gives the first identity. Since $U_1^2$ acts by inversion, it takes $P_t$ to $P_{-t}$ by conjugation. This gives the second identity. Summing the projections along each orbit proves the final statement.
\end{proof}

For the hyperbolic group the rank is $1$. Write $\xi_{st}$ for the unit vector with entries
\[
 \xi_{st}(i,a)=m^{-1/2}\mathbf1_{i=s}w^{at}.
\]
These vectors form an orthonormal basis. In the matrix product the sum over $b$ forces $i=-t$, giving
\[
 U_f \xi_{st}=f(-t,s)\xi_{-t,s}.
\]
In particular there is one permutation of the basis for the entire family, with weights constant along each orbit when $H_f$ commutes with $F$.

\begin{proposition}\label{spectrum}
For a rotation-invariant $f$ and the hyperbolic pairing, let $\mathcal O$ run over the orbits of the rotation on $\Z_m^2$. Write $j_{\mathcal O}=\#\mathcal O$ and let $z_{\mathcal O}$ be the common phase on the orbit. Then
\[
 \det(XI-U_f)=\prod_{\mathcal O}
       \big(X^{j_{\mathcal O}}-z_{\mathcal O}^{j_{\mathcal O}}\big).
\]
When all phases are roots of unity the order is the least common multiple of the orbit lengths and the orders of all the phases.
\end{proposition}
\begin{proof}
On the orbit of length $j$ the unitary is $z$ times a cyclic permutation. Its eigenvalues are $z$ times all the $j$-th roots of unity, giving the polynomial. Its $k$-th power is the identity precisely when $j$ divides $k$ and $z^k=1$.
\end{proof}

For the table with entries $a,b,c$ in order $9$ the polynomial is
\[
 (X-a)(X^4-b^4)(X^4-c^4).
\]
For its dephased version this becomes $(X-1)(X^4-1)(X^4-q^4)$. Only the combination $ac/b^2$ survives in the dephasing, whereas each of $a,b,c$ occurs in the spectrum before dephasing.

Another choice of representative gives a particularly small perturbation of a Fourier matrix. Take $K=L$ and change the single phase $f(0,0)$ to $z$. With $v=m^{-1/2}\mathbf1_K$ we have $n=m^2$ and
\[
 U_1v=v,\qquad U_f=U_1+(z-1)vv^*.
\]
Indeed the entries of $F$ on $K\times K$ are all $1$, and the Fourier transform of $\mathbf1_K$ is $m\mathbf1_K$. In this case only one eigenvalue moves. For $G=\Z_9$ and $K=3\Z_9$ we obtain such a circle through the cyclic Fourier matrix, just as for $\Z_3^2$ with the hyperbolic pairing.

This last construction raises a converse question. Suppose we vary some entries of $F$ by the same phase, keeping all other entries fixed. How few entries can we change if we want a commuting circle? This is related to the study of trades by \'O Cath\'ain and Wanless \cite{trade}, who characterize rectangular trades of size $n$ by the rank of the rectangle. Crnkovi\'c, Egan and \v Svob \cite[Theorem~6.3]{switching} proved that every nonempty trade in a complex Hadamard matrix has size at least $n$. Varying a common phase continuously gives divisibility by $n$. Under commutation we can also determine the position and shape of every trade of size $n$ of this kind.

\begin{theorem}\label{trades}
Let $D$ be a nonempty subset of $G^2$. Suppose that the matrices obtained by multiplying the entries of $F$ on $D$ by $z$ are Hadamard and commute with $F$ for every $z\in\T$. Then $\#D$ is a multiple of $n$. We have $\#D=n$ precisely for
\[
 D=(a+K)\times(a+K),\qquad K=K^\perp,\qquad 2a\in K.
\]
Every such square gives a pairwise commuting circle.
\end{theorem}
\begin{proof}
Put $A=F\circ\mathbf1_D$ and $P=AF^*/n$. On multiplying the varied matrix on the right by $F^*/n$ we obtain
\[
 I+(z-1)P=(I-P)+zP.
\]
This is unitary for every $z$. The coefficient of $z$ in the product with the adjoint, in the order adjoint times matrix, gives $(I-P)^*P=0$. Hence $P=P^*P$ is self-adjoint and $P^2=P$. The commutation assumption gives $PF=FP$. Since $A=PF$ we obtain
\[
 \#D=Tr(AA^*)=n\,Tr(P)=n\,\operatorname{rank}(P).
\]

Suppose now that $\#D=n$. Write $P=vv^*$ for a unit vector $v$. Its line is stable under $F$, and if $Fv=\sqrt n\,\lambda v$ then $A=\sqrt n\,\lambda vv^*$. Put $S=\{x:v(x)\ne0\}$. Thus $D=S\times S$, $\#S=\sqrt n$ and the restriction of $F$ to $S\times S$ has rank one.

Fix $a\in S$. Taking rectangles with one corner at $(a,a)$ gives
\[
 1=\frac{\beta(x,y)\beta(a,a)}{\beta(x,a)\beta(a,y)}
   =\beta(x-a,y-a)\qquad(x,y\in S).
\]
The subgroup $K$ generated by the differences $x-a$ is totally isotropic. Its order is at most $\sqrt n$ since $K\subset K^\perp$, and at least $\sqrt n$ since $S\subset a+K$. This forces $S=a+K$ and $K=K^\perp$.

Finally $A$ commutes with $F^2=nJ$, so $S=-S$, or equivalently $2a\in K$. Conversely take such a coset. It is the fibre of $s=\pi(a)$ with $s=-s$. The pair $(s,s)$ is fixed under rotation. Varying just that entry of the table gives the required circle by Theorems~\ref{torus} and \ref{product}.
\end{proof}

There is an immediate application to several independent changes. Fix distinct squares $D_j=S_j\times S_j$ as in Theorem~\ref{trades}. Consider the affine formula
\[
 F+\sum_j (z_j-1)(F\circ\mathbf1_{D_j}),\qquad z_j\in\T.
\]
If two squares meet, putting their two phases equal to $-1$ and the others equal to $1$ produces an entry of modulus $3$. Conversely, if the squares are disjoint, the sets $S_j$ are disjoint. The corresponding rank one projections are orthogonal, all commute with $F$, and the displayed family consists of pairwise commuting Hadamard matrices.

\begin{corollary}\label{packing}
The number of independent phases in this affine construction is at most $\sqrt n$. For odd $n$ it is at most one. For the hyperbolic pairing on $(\Z_2)^r\times(\Z_2)^r$ the bound $\sqrt n$ is attained.
\end{corollary}
\begin{proof}
The first bound follows by counting disjoint sets of size $\sqrt n$. In odd order $2a\in K$ implies $a\in K$, so all the sets contain $0$. In the last example take all the cosets of the same coordinate subgroup. Every coset is fixed under negation.
\end{proof}

For example, on $\Z_4$ the two cosets of $K=\{0,2\}$ give the family
\[
 \begin{pmatrix}
 z&1&z&1\\
 1&it&-1&-it\\
 z&-1&z&-1\\
 1&-it&-1&it
 \end{pmatrix},\qquad z,t\in\T.
\]
At $z=t=1$ this is the usual cyclic Fourier matrix. In this example the two independent terms change the eigenvalues on the lines spanned by $(1,0,1,0)$ and $(0,1,0,-1)$, respectively. Their disjoint supports make simultaneous commutation especially transparent.

We finish with a comparison of two ways of associating algebraic objects to a family. The unitary matrices $V_f$ give an ordinary representation on $\C^n$. The quantum permutation group of a Hadamard family is obtained from the projections onto its row quotients, as in \cite{families}. For the latter construction dephasing and a fixed permutation of columns leave the Hopf image unchanged. This follows because row phases disappear from the projections and the permutation gives unitary conjugation of the representation.

\begin{proposition}\label{winding}
For the hyperbolic pairing on $\Z_m^2$, $m\ge2$, the circle with only $f(0,0)$ varying generates the full quantum permutation group of the formal family $F_m\otimes_Q F_m$. Its normalized matrices are simultaneously diagonalizable with only one moving eigenvalue.
\end{proposition}
\begin{proof}
The rank one formula proves the spectral assertion. Interchange the two column coordinates to put the product in the convention of \cite{families}. After dephasing, the exponent of $z$ in the phase table is
\[
 \mathbf1_{i\ne0}\mathbf1_{j\ne0}
 =1-\mathbf1_{i=0}-\mathbf1_{j=0}+\mathbf1_{i=0}\mathbf1_{j=0}.
\]
Modulo row and column functions this is the indicator of a single entry. By \cite[Theorem~6.10]{families} the winding has minimum energy and generates the full formal group of this product.
\end{proof}

Here the full group means the group of the given Di\c t\u a family. A single phase need not give this group, as one sees already by taking $z=1$.

The two axes of a hyperbolic plane give the simplest case where we can compare families arising from different isotropic subgroups. We return to $G=\Z_m^2$ and put
\[
 (H_f)_{ia,jb}=w^{ib+aj}f(i,j),\qquad
 (K_g)_{ia,jb}=w^{ib+aj}g(a,b).
\]
Here both functions are invariant under the rotation. Write
\[
 P(f)=\{v\in\Z_m^2:f(u+v)=f(u)\text{ for every }u\in\Z_m^2\}.
\]
This is a subgroup, stable under rotation. In this calculation the Fourier transform of a table uses the ordinary dot product,
\[
 \widehat g(k,l)=m^{-2}\sum_{a,b}g(a,b)w^{-ka-lb}.
\]

\begin{theorem}\label{axes}
The matrices $H_f$ and $K_g$ commute exactly when
\[
 \operatorname{supp}\widehat g\subset P(f).
\]
Equivalently, $g$ is invariant under translation by $P(f)^\perp$, where the annihilator here is taken for the ordinary dot product.
\end{theorem}
\begin{proof}
Remove the common unitary $U_1=F/m$ on the right after normalization by $m$. Both matrices commute with $U_1$, so this does not change the commutation test. The first resulting matrix is diagonal with entries $f(s,t)$ in the basis $\xi_{st}$. For the second, interchange the two coordinates and use the basis
\[
 \eta_{uv}(i,a)=m^{-1/2}\mathbf1_{a=u} w^{iv}.
\]
The entries of the change of basis matrix are $\langle\eta_{uv},\xi_{st}\rangle=m^{-1}w^{sv-tu}$. In the first basis the entry in row $(s,t)$ and column $(s',t')$ of the second operator is therefore
\[
 \frac1{m^2}\sum_{u,v}g(u,v)w^{(s-s')v-(t-t')u}
 =\widehat g(t-t',s'-s).
\]
For every nonzero entry the two corresponding diagonal values of the first operator must agree. Each difference occurs at all base points, so the required differences are periods of $f$. Since $P(f)$ is invariant under rotation this gives precisely the support condition. The last assertion follows by Fourier inversion.
\end{proof}

In prime dimension the arithmetic of the original example reappears. This time the square root of $-1$ determines whether one can take a nonconstant table from each axis.

\begin{corollary}\label{axesprime}
Suppose $m=p$ is an odd prime. For $p=3\ (4)$ the two matrices commute only if at least one table is constant. For $p=1\ (4)$ two nonconstant tables give commuting matrices precisely when both are constant on the cosets of the same line
\[
 \{(s,bs):s\in\F_p\},\qquad b^2=-1,
\]
with either choice of the square root in $\F_p$.
\end{corollary}
\begin{proof}
For nonconstant $f,g$ the support condition forces $P(f)$ to be a nonzero proper subspace. The rotation has an invariant line exactly when $-1$ has a square root. Each such line is its own annihilator for the dot product, because $1+b^2=0$. Apply Theorem~\ref{axes} in both directions.
\end{proof}

For instance at $p=5$ take $b=2$ and use the phase $z$ on the line $t=2s$, with value $1$ elsewhere. This function is invariant under the rotation and under translations along the line. It can be used on either axis with independent phases. At $p=3$ we cannot make a pair in this way, even with arbitrary rotation-invariant phases.

The program \texttt{commuting.py} checks the product identity by exact arithmetic for the hyperbolic group $\Z_3^2$ and the cyclic groups $\Z_9,\Z_{27}$ with their standard pairings, taking $K$ of order $3$ in each case. There are $27$ rotation-invariant tables with cube root entries and $729$ ordered products per group. For the two groups of order $9$ direct powering gives order $4$ at the constant table $1$ and order $12$ for each of the other $26$ tables. The scripts \texttt{rotation.py} and \texttt{stability.py} check the character calculation and finite examples of the estimates of Sections 5 and 6.

The construction uses a fixed ordering of the rows and columns. A permutation acting on the columns alone can destroy commutation. This suggests a further question, now about continuous Hadamard families in general.

\begin{question}
Which continuous families of complex Hadamard matrices can be made pairwise commuting by the same permutation of the columns at every parameter?
\end{question}

Already for a deformed tensor product, the two factors determine which coordinates can be matched by such a permutation. The problem of finding the largest commuting subfamilies therefore involves both the parameters and the factors.

\section*{Code and Reproducibility}
\phantomsection\addcontentsline{toc}{section}{Code and Reproducibility}

The companion archive, containing this manuscript, its \LaTeX{} source,
the seven computational checks, their recorded outputs and instructions,
is available at Zenodo:
\href{https://doi.org/10.5281/zenodo.25661684}{\nolinkurl{10.5281/zenodo.25661684}}.
The programs use only the Python 3.10+ standard library. From the
extracted code directory, run \texttt{python3 check.py}, with assertions
enabled, to replay the checks and compare their outputs with the
supplied reference files.

The script \texttt{bent3.py} verifies the small-order graph-array
enumerations and the fixed-phase bounds in Section 7, and
\texttt{seven.py} implements the integer comparisons for the sharp
order-seven residual in that section. The script \texttt{spins.py}
checks the ternary examples, their enumeration and the order-29
calculation in Sections 8 and 9. The program \texttt{stability.py}
checks finite examples of the estimates of Sections 5 and 6 and
the linearized dimension calculation in Section 10.
The script \texttt{nine.py} computes the cyclotomic polynomial
expressions and checks the resultant calculations of Section 10.
The scripts \texttt{rotation.py} and \texttt{commuting.py}
verify the rotation calculation and the explicit commuting-family
examples of Sections 11 and 12.

The README describes the exact integer and cyclotomic computations
and distinguishes the numerical checks in \texttt{stability.py}
from the exact calculations. The code supplies reproducible checks
of the finite examples and finite steps in the proofs; it is not a
replacement for the general arguments.

\medskip
\noindent{\small\textit{Email address:} \href{mailto:sapinedamoscience@gmail.com}{\texttt{sapinedamoscience@gmail.com}}}
\end{document}